\documentclass[11pt]{amsart}
\usepackage{aranstyle}
\RequirePackage{amssymb,amsmath,mathtools}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\backmattersection}[1]{\section*{#1}}
\newcommand{\nocompetinginterests}{The author declares no competing interests.}
\newcommand{\nofunding}{This research received no specific funding.}
\usepackage{array,longtable,booktabs,calc}
\providecommand{\tightlist}{}
\title[Realisations of 3-Configurations]{Rational Realisations, Recognition and Topological Drawings of 3-Configurations}
\author{Aran S. Ziegler}
\address{Auckland University of Technology, Auckland, New Zealand}
\email{pvx6961@autuni.ac.nz}
\date{30 December 2026}
\thanks{Version 2. ORCID: \href{https://orcid.org/0009-0004-8313-9696}{0009-0004-8313-9696}. CC BY 4.0.}
\hypersetup{pdftitle={Rational Realisations, Recognition and Topological Drawings of 3-Configurations},pdfauthor={Aran S. Ziegler}}

\begin{document}
\begin{abstract}
We prove the 2006 conjecture of Boben, Gr\"unbaum, Pisanski
and \v Zitnik in its stronger rational form.
Every ordinary three-connected \((n_3)\) configuration with
\(n>10\) admits a faithful rational realisation.
We also prove that every ordinary \((n_3)\) configuration
admitting a faithful real realisation admits a rational one.
The proof combines finite small cases, cyclic edge cuts,
relative differential rank and rational points of a closing
cubic. These results, including an independent-gradient
existence theorem for the large cyclic cut case, are
formalised in Lean~4.

We then characterise faithful realisability of all finite
subcubic bipartite incidence graphs by six forbidden induced
subgraphs. This gives deterministic linear-time recognition
and an exact minimum stress dimension. For a connected
ordinary configuration of order at least eleven, the minimum
number of nonstraight lines in a topological realisation
equals the number of disjoint Pappus and Desargues
subconfigurations with one flag missing. We determine the extremal count. We also characterise
arbitrary prescribed omissions when
surplus incidences are permitted. The minimum number of
ignored flags is computable in linear time for connected ordinary
configurations of order at least eleven, and its maximum over those of order \(n\) is
\(\lfloor n/10\rfloor\) for \(n\geq90\).
These constructions give counterexamples to single-omission
assertions for distinct weak straight representations.
\end{abstract}
\maketitle
\section{Introduction}
A point--line configuration prescribes incidences between a finite set of points and a finite set of lines, without initially giving coordinates for either. In an ordinary $(n_3)$ configuration there are $n$ points and $n$ lines. Every point belongs to three lines, every line contains three points, and two different points lie together on at most one of the specified lines. Geometrically, such a presentation must give distinct points and distinct genuine straight lines, with exactly the specified point--line incidences. In particular, showing that all prescribed incidences hold without excluding the unwanted ones is insufficient.

There are obstructions even at small orders: the Fano and M\"obius--Kantor configurations and one of the ten configurations of order ten are not geometric over the reals. Sturmfels and White~\cite{SturmfelsWhite} gave rational realisations for the then-classified configurations of orders eleven and twelve (31 and 228 types). Gr\"unbaum~\cite[Section 2.3]{Grunbaum} records Gropp's identification of the missing order-twelve type and credits Sturmfels with its rational realisation. In 2006, Boben, Gr\"unbaum, Pisanski and \v Zitnik~\cite[p.~408, Conjecture 1]{BGPZ} proposed that every three-connected configuration of order greater than ten is geometrically realisable, and suggested that the realisations may always be chosen rational. Their three-connectedness condition refers to the Levi graph: the bipartite incidence graph on the point and line labels. In his 2009 monograph Gr\"unbaum~\cite[Section~2.11, Question 4]{Grunbaum} posed the separate question whether realisability of an ordinary configuration implies rational realisability; he also asked whether at least a quadratic extension of $\Q$ always suffices. Kocay~\cite{Kocay} established rational realisability for all 2,036 configurations of order thirteen in 2021.

A recent result of Hsu~\cite{Hsu} gives a randomised polynomial-time recognition method for the triangle-free class, with realisations over fields of degree at most two for yes-instances. In that class, his result also gives independent incidence gradients for the yes-instances of large cyclic edge connectivity and rational realisability in the small-cut case (the latter is stated even for inputs with no four-cycle). Those are conditional realisability statements, not a solution to the universal existence question. Roy~\cite[Sections 10--12]{Roy} develops related constructive charts, stress circulations and cycle return equations for sparse incidence schemes; his subcubic bound and reducedness algorithm concern the scheme structure, and allow empty exact schemes. Here we obtain both the universal existence result and the rational conclusion.

\begin{theorem}\label{thm:main}
Every ordinary $(n_3)$ configuration with $n>10$ whose Levi graph is three-vertex-connected has a faithful realisation over $\Q$.
\end{theorem}
This proves Conjecture~1 of~\cite{BGPZ} in the stronger form suggested there.
\begin{corollary}\label{cor:real}
Every configuration in Theorem~\ref{thm:main} has a faithful real realisation.
\end{corollary}
\begin{theorem}\label{thm:rational}
Every ordinary finite $(n_3)$ configuration with a faithful real realisation has a faithful rational realisation.
\end{theorem}
This proves the rational assertion of~\cite[Section~2.11, Question 4]{Grunbaum}. The real and rational drawings need not lie in a prescribed realisation-space component. The conclusions do not impose collinearities or noncollinearities on triples of points beyond the incidences with the specified lines.

A cyclic edge cut is a cut whose two sides each contain a cycle; write \(c(G)\ge5\) if every such cut has size at least five (including when there are none). We give the following stronger differential statement for the main class of inputs.
\begin{theorem}\label{thm:large}
Let \(G\) be the connected Levi graph of an ordinary \((n_3)\) configuration with \(n\ge14\) and \(c(G)\ge5\). There exists a faithful rational projective realisation at which the real differentials of all \(3n\) homogeneous incidence equations are independent.
\end{theorem}
This final differential assertion is confined to its stated class; the other theorems do not require smoothness of a given drawing.

The differential conclusion also controls what happens when
a prescribed incidence is removed. We use it to characterise
faithful realisability for every finite bipartite incidence
graph of maximum degree three, allowing unequal class sizes
and deficient labels. The six minimal forbidden induced
subgraphs give a deterministic linear-time solution of
CG-Open15 in~\cite{SCM}. For connected ordinary configurations
of order greater than ten, the only obstructions are induced
Pappus or Desargues configurations with one flag deleted.
This also addresses the obstruction questions
in~\cite[Section~2.11, Questions~2 and~3]{Grunbaum}.

The incomplete Pappus and Desargues subconfigurations
are pairwise disjoint. Their number determines both the
minimum number of line labels that must be removed for a
faithful straight drawing and the minimum number that must
be nonstraight in an exact pseudoline drawing. The latter
equality requires a separate geometric construction.
We give the resulting extremal formula for the topological
question in~\cite[Section~2.11, Question~1]{Grunbaum}.
Finally we distinguish these requirements from allowing
unintended incidences and ignoring prescribed flags.

\subsection*{Formal verification}
The precise types of the two statements and the explicitly stronger rational form of the 2006 conjecture were checked in Lean 4.24.0 against the pinned Mathlib revision. The support archive contains the selected transitive project source closure (1,304 modules), the replay plan, and the actual verification logs. The final theorem and literal type audit report only the standard Lean axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Section~\ref{sec:verification} gives the exact names and scope of the checks. We present a computer-certified proof: the exposition gives the reductions, algebraic construction and main certificate arguments; the longer relative-rank case reductions and finite coverage checks are stated with an account of their mechanisms and exact references to their machine-checked proofs in the supplement. The exposition does not purport to reproduce every formal case reduction line by line.

The additional recognition, obstruction, topological and
weak-representation results in
Sections~\ref{sec:recognition}--\ref{sec:weak-drawings}
are proved in the text, with supplementary exact finite
checks. The Lean verification covers their stated
large-cut and small-order inputs.

\section{Projective coordinates and stresses}\label{projective-coordinates-and-stresses}

Write \(P,L\) for the disjoint label sets of size \(n\), and \(E\subseteq P\times L\) for the flag relation. The Levi graph is simple, cubic and bipartite, with girth at least six. A faithful affine realisation over a field \(K\) consists of distinct points \(p_i\in K^2\) and distinct genuine affine lines \(a_jX+b_jY+c_j=0\), with \((a_j,b_j)\ne(0,0)\), such that \(a_j(p_i)_1+b_j(p_i)_2+c_j=0\) if and only if \(E(i,j)\). No order of the points on a named line is imposed. Three-vertex-connectivity means the graph has at least four vertices and remains connected after deletion of any at most two vertices.

Represent a projective point or line by a nonzero vector of \(K^3\). Write \[
 [u,v]=u\times v,\qquad \langle u,v\rangle=u\cdot v.
\] Incidence means orthogonality, and two vectors of the same polarity represent different objects precisely when their cross product is nonzero.

All constructions below take place in these coordinates. A projective realisation over an infinite field can be put into an affine chart over the same field. Indeed, choose a line at infinity avoiding the finitely many points and distinct from every named line. A projective change of coordinates over the chosen field then gives an affine realisation over that field.

For every flag \(ij\), put \[
 f_{ij}(p,\ell)=p_i\cdot\ell_j.
\] Its differential on velocities \(u_i,v_j\) is \[
 df_{ij}(u,v)=u_i\cdot\ell_j+p_i\cdot v_j.
\] A dependence of the differentials is a family of real weights \(w_{ij}\), supported on the flags, satisfying \[
 \sum_{j\sim i}w_{ij}\ell_j=0,\qquad
 \sum_{i\sim j}w_{ij}p_i=0. \tag{2.1}
\] We call such a family a stress.

\begin{lemma}\label{lem:stress}
In an exact realisation of a connected ordinary configuration, a stress having one zero flag weight vanishes identically.
\end{lemma}

\begin{proof}
At a vertex, any two of the three incident opposite-polarity vectors are linearly independent. If one weight is zero, the local equation in (2.1) therefore forces both remaining weights to vanish. Connectedness propagates the conclusion. 
\end{proof}

A particularly convenient certificate of independence is consequently a velocity assignment for which all but one of the flag equations have zero derivative, and the remaining derivative is nonzero. Pairing with a putative stress makes that last weight zero, and Lemma~\ref{lem:stress} applies.

This observation substantially reduces the size of the finite certificates. For an integer coordinate table \(p,\ell\), integer velocities \(u,v\) and a selected flag \((a,b)\), the checker verifies \[
\begin{aligned}
 p_i\cdot\ell_j=0&\iff E(i,j),\\
 u_i\cdot\ell_j+p_i\cdot v_j\ne0
 &\iff (i,j)=(a,b)\qquad (ij\in E),
\end{aligned}
\] together with liveness and separation of the two label sets.

\begin{sloppypar}\textbf{Formal correspondence.} \nolinkurl{Config.Placement},\allowbreak{} \nolinkurl{Drawn},\allowbreak{} \nolinkurl{Affine},\allowbreak{} \nolinkurl{chart},\allowbreak{} \nolinkurl{Independent},\allowbreak{} \nolinkurl{Strong},\allowbreak{} \nolinkurl{Stress.propagate},\allowbreak{} \nolinkurl{single_motion},\allowbreak{} \nolinkurl{Check.Witness} and \nolinkurl{Check.witness}.\end{sloppypar}

\section{Reduction to the large cyclic-cut case}\label{reduction-to-the-large-cyclic-cut-case}

\subsection{Components and edge cuts}\label{components-and-edge-cuts}

For a vertex set \(S\) of the Levi graph let \(\delta(S)\) denote the size of its edge boundary. Let \(a\) count boundary edges with their point in \(S\), and \(b\) those with their line in \(S\). Counting the internal flags in two ways gives \[
 a-b=3\bigl(|P\cap S|-|L\cap S|\bigr). \tag{3.1}
\] In particular, there is no bridge. A two-edge cut has one edge of each orientation. A three-edge cut has all three edges of the same orientation, and a four-edge cut has two of each.

Each connected component is balanced and is itself an ordinary configuration. Rational drawings of the components can be combined by successively applying rational projectivities that avoid all unwanted cross-component contacts. Each forbidden contact is a proper polynomial condition on the transformation, and there are only finitely many. This proves the reduction of Theorem~\ref{thm:rational} to connected inputs.

A \(3\)-vertex-connected cubic Levi graph has no two-edge cut. Conversely, a connected ordinary Levi graph with \(c(G)\ge5\) has no cut of size one or two. In the latter assertion a two-edge cut would have cyclic sides by the cubic degree count. The same count and the connectivity argument obtained by assigning at most two deleted vertices to the sides of a putative separation show that such a graph is \(3\)-vertex-connected.

\subsection{Two-edge cuts with a given real realisation}\label{two-edge-cuts-with-a-given-real-realisation}

Here the real-feasibility hypothesis is essential to the proof. Restrict the supplied realisation to each side of the cut.

Every nonempty subset of a proper induced subgraph of a connected cubic graph contains a vertex of induced degree at most two. Otherwise it would form a closed cubic part of the original graph. Peel vertices of degree at most two and rebuild in reverse order.

At degree zero, choose a free rational approximant. At degree one, approximate in the pencil defined by the neighbour. At degree two, take the cross product of the two previously reconstructed neighbours, with suitable scalar normalisation. Separation in the original drawing guarantees that this last operation has a nonzero limit. These operations give rational approximants converging to the original placement and satisfying the internal incidence equations.

There remain two crossing flags. A useful projective correction has the form \[
 T(p)=p+(p\cdot r)v,\qquad
 T^*(\ell)=(1+v\cdot r)\ell-(v\cdot\ell)r.
\] It satisfies \[
 T(p)\cdot T^*(\ell)=(1+v\cdot r)\,p\cdot\ell. \tag{3.2}
\] For crossing flags \(p\ell\) and \(qm\), where \(p,m\) lie on the moving side, the equations for \(v\) are \[
\begin{aligned}
 v\cdot((p\cdot r)\ell)&=-p\cdot\ell,\\
 v\cdot((q\cdot m)r-(q\cdot r)m)&=-q\cdot m.
\end{aligned}
\] Choose \(r\) so that its limiting pairings with \(p,q\) are nonzero. At the original drawing the limiting coefficient vectors are nonzero multiples of the distinct lines \(\ell,m\). Thus the two equations have a rational solution tending to zero along the approximating sequence. Equation (3.2) preserves the internal incidences. All required strict inequalities eventually hold.

This proves the rational-redrawing assertion in the two-edge case without a classification of automatic incidences.

\subsection{Proper induced subgraphs and cuts of size three or four}\label{proper-induced-subgraphs-and-cuts-of-size-three-or-four}

Suppose every nontrivial edge cut has at least three edges. We need rational realisations of the two induced sides even when no realisation of the whole graph has been supplied.

The useful strengthening of the preceding peeling argument is that one can reserve an additional potential flag while peeling a proper induced subsystem. If a nonempty set had three active constraints at each of its vertices after adding that one potential flag, all its original outgoing edges would have to be supplied at the two ends of the reservation. This would give boundary at most two.

Reverse peeling, together with a small perturbation at a reserved endpoint, removes any unwanted contact while preserving earlier strict conditions. At that endpoint the reservation leaves at most one actual constraint at the relevant insertion. The two opposite labels are distinct, so motion in its allowed pencil can remove the unwanted contact. Rational approximation and finite repetition give a legal placement. The initial distinct placement is constructed by the same sparse insertion argument, using the square prohibition at forced crosses.

Choose a minimum cyclic cut of size three or four. Its edges have distinct ends on either side. Indeed, a vertex incident with two cut edges could be moved across the cut, decreasing its size while preserving the cyclic cores.

For a three-edge cut orient the configuration so that the moving ports are three points. The moving side can be arranged to have either three noncollinear ports or a common carrier containing no additional named point. The latter assertion requires the reserved-contact argument when the carrier is unnamed.

In the triangle case, choose target points on the three fixed port lines in general position. In suitable frames a diagonal projectivity matches them, with two free ratios available for the remaining inequalities. In the collinear case, choose a general transversal to the fixed port lines and use its three intersections as targets. The projectivity on the source carrier is fixed by these three marks. The extension to the plane retains the freedom needed to exclude other cross contacts. A clean source carrier is crucial in this step.

For a four-edge cut choose a smallest cyclic side of a minimum cut. The structural argument excludes adjacency between its ports and controls the possible simultaneous contacts on the other side. Normalize the two moving point ports to the first two coordinate points and the line ports to \[
 (1,1,0),\qquad (p,q,r),\qquad pq\ne0.
\] The fixed point ports become \((0,0,1)\) and \((u,v,1)\), with \(uv\ne0\). For parameters \(k,t\), put \[
 D=qv+kpu,\qquad S=-r+t(p-q).
\] The transformations \[
\begin{aligned}
 (x,y,z)&\longmapsto \bigl(D(x+tz),\,kD(y-tz),\,kSz\bigr),\\
 (a,b,c)&\longmapsto \bigl(kSa,\,Sb,\,D(c+(b-a)t)\bigr)
\end{aligned} \tag{3.3}
\] multiply every point-line pairing by \(kDS\). They realize the four prescribed cross contacts in the normalised frames.

The choice of the fixed frame includes a finite set of forbidden coordinate ratios. These exclude identically vanishing unwanted reverse contacts. One first avoids the finitely many exceptional values of \(k\), given by polynomials of degree at most two, and then the remaining linear exclusions in \(t\). When \(p=q\), distinction of the two moving lines gives \(r\ne0\), so the same construction works.

The resulting union realizes the entire incidence matrix exactly.

\begin{sloppypar}\textbf{Formal correspondence.} \nolinkurl{Config.components},\allowbreak{} \nolinkurl{no_bridge},\allowbreak{} \nolinkurl{three_excludes_two},\allowbreak{} \nolinkurl{two_approx},\allowbreak{} \nolinkurl{Lim.correct},\allowbreak{} \nolinkurl{two_edge_rational},\allowbreak{} \nolinkurl{Local.legal_part},\allowbreak{} \nolinkurl{Local.rational_side},\allowbreak{} \nolinkurl{Three.rational},\allowbreak{} \nolinkurl{Four.rational},\allowbreak{} \nolinkurl{Four.affine} and \nolinkurl{Four.smallCuts}.\end{sloppypar}

\subsection{Orders through thirteen}\label{orders-through-thirteen}

The following table gives the small-order catalogue actually certified in the formal proof.

\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
Order & Catalogue entries & Rational witnesses & Real obstructions \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
7 & 1 & 0 & 1 \\
8 & 1 & 0 & 1 \\
9 & 3 & 3 & 0 \\
10 & 10 & 9 & 1 \\
11 & 31 & 31 & 0 \\
12 & 229 & 229 & 0 \\
13 & 2,036 & 2,036 & 0 \\
\textbf{Total} & \textbf{2,311} & \textbf{2,308} & \textbf{3} \\
\end{longtable}

For positive order below fourteen, two distinct components are impossible because each has order at least seven. The empty configuration is treated separately.

The coverage verification starts with a single triple. At each stage an unsaturated point is chosen and all admissible choices of the other members of its next line are considered. Repeated pairs and exceeded valencies are prohibited. A reduction to an earlier state must supply independent permutations of the point and line labels and prove entrywise equivalence. Consequently a canonical-labelling program is unnecessary in the trusted proof. The complete trace has 106,055 states and 231,365 extensions. Its terminal comparison is with the literal catalogue.

For every positive row the certificate contains integer homogeneous coordinates. There are exactly \[
 \sum_{\text{positive rows}}n(2n-1)=734\,234
\] pair tests, consisting of \(n^2\) incidence tests and \(2\binom n2\) same-polarity separation tests per row. Liveness is checked in addition.

The three omitted rows have independent algebraic nonexistence proofs. Normalization by a projective frame and the stated determinant equations give a contradiction in order seven. In order eight the remaining parameter satisfies \(s^2-s+1=0\). For the exceptional order-ten table the elimination is particularly short. Four normalised flag equations give \[
\begin{aligned}
 ab-ad-bd &=0,\\
 1+ac-vc &=0,\\
 w-b-c &=0,\\
 vw-dv-dw+2d-1 &=0.
\end{aligned}
\] A polynomial combination gives \[
 d(-b-ac)^2=0.
\] The designated nonincidences and the frame normalisation require both factors to be nonzero.

This proves the two field statements through order thirteen, including all three genuine negative cases. The logical coverage result requires only that every configuration be represented. The historical enumeration of distinct isomorphism types and the certificate of coverage have different roles.

\begin{sloppypar}\textbf{Formal correspondence.} \nolinkurl{Config.Check.Census.coverage},\allowbreak{} \nolinkurl{Check.counts},\allowbreak{} \nolinkurl{Check.exact_catalogue},\allowbreak{} \nolinkurl{Check.no_seven},\allowbreak{} \nolinkurl{Check.no_eight},\allowbreak{} \nolinkurl{Check.no_ten},\allowbreak{} \nolinkurl{Config.small_fields} and \nolinkurl{through_thirteen}.\end{sloppypar}

\subsection{Completion of the reduction}\label{completion-of-the-reduction}

The preceding arguments leave exactly the rational existence problem for connected ordinary configurations of order at least fourteen with \(c(G)\ge5\).

More precisely, let \(\mathcal L\) denote that existence assertion. Then \[
 \text{Theorem }\ref{thm:main}\iff\mathcal L
 \quad\text{and}\quad
 (\text{Corollary }\ref{cor:real}\land\text{Theorem }\ref{thm:rational})\iff\mathcal L.
\] For the forward implications use the connectivity consequence of the cyclic-cut bound. For the reverse implications use the small-order classification, three- and four-edge gluing, the conditional two-edge construction for real inputs and the component reduction.

These equivalences are \nolinkurl{Config.rational_iff_large} and \nolinkurl{Config.joint_iff_large}. Thus Theorem~\ref{thm:large} is sufficient to settle both questions.

\section{Choosing the subconfiguration to remove}\label{choosing-the-subconfiguration-to-remove}

From now on assume the hypotheses of Theorem~\ref{thm:large}.

A theta consists of three internally disjoint paths with common distinct ends, called poles. An arm of length one is allowed. Let the three edge lengths be \(a,b,c\), and set \(m=a+b+c\).

Every host under consideration contains a theta. Delete a vertex, join two of its neighbours by a simple path in the connected complement, and join the third neighbour to that path at its first contact. Restoring the deleted vertex gives the three paths. Choose a theta minimizing the actual sum \(m\), and order the lengths increasingly.

Two consequences of minimality will be used repeatedly.

\begin{itemize}
\tightlist
\item
  If a connected set avoiding a vertex \(x\) contains three neighbours of \(x\), then there is a theta of length at most the size of the set plus two.
\item
  For an exterior path of length \(r\) joining two internal positions on different arms, all five segments into which those positions divide the theta have length at most \(r\). For positions on the same arm, the gap and both other arm lengths are at most \(r\).
\end{itemize}

The second assertion follows by taking the alternative thetas in the union of the original theta and the return path. The first assertion supplies particularly convenient finite certificates of violations of minimality.

The shortest theta is induced. Its two poles have no unused incident edges, and every internal vertex has a third neighbour outside the theta. We call these neighbours \textbf{pins}. Repeated pins are impossible except at the midpoints of the two length-four arms of a \(244\) theta. In that exception, adjoining the repeated neighbour produces the once-subdivided complete graph \(K_4\), with six distinct exterior contacts at its six side vertices. A common exterior neighbour of two adjacent sides would make a square. A common neighbour of the relevant opposite sides gives a shorter theta.

Accordingly, the proof first uses any once-subdivided \(K_4\) having this single-contact property, wherever it occurs in the host. We call this the \textbf{priority quadrangle} case. Otherwise a shortest theta has distinct pins.

The notation \(244\), for example, denotes arm lengths \(2,4,4\), so that the three lists of internal vertices have lengths \(1,3,3\).

Bipartiteness gives the same parity for all three arm lengths. Girth at least six gives \[
 a+b,\ b+c,\ c+a\ \ge6.
\] Thus \(m\ge9\), and the complete list through \(m=13\) is \[
\begin{array}{c|l}
m& (a,b,c)\\ \hline
9&333\\
10&244\\
11&155,\ 335\\
12&246,\ 444\\
13&157,\ 337,\ 355 .
\end{array} \tag{4.1}
\]

\begin{sloppypar}\textbf{Formal correspondence.} \nolinkurl{Config.Lift.Route.first},\allowbreak{} \nolinkurl{sorted},\allowbreak{} \nolinkurl{lower},\allowbreak{} \nolinkurl{same_arm},\allowbreak{} \nolinkurl{separate_arms},\allowbreak{} \nolinkurl{host},\allowbreak{} \nolinkurl{resolve},\allowbreak{} \nolinkurl{Four.single} and \nolinkurl{Four.boundary}. The priority predicate used by the final proof is \nolinkurl{Config.Lift.Harbor.Priority}.\end{sloppypar}

\section{The exterior and its relative differential}\label{the-exterior-and-its-relative-differential}

Let \(D\) be the deleted set, \(H=V(G)\setminus D\) its induced exterior and \(Z\) the pins. In the theta case \[
 |D|=m-1,\qquad |Z|=m-3 .
\] Delete \(Z\) from \(H\). Retain the vertices \(W\) of all tree components of the resulting graph, and put \[
 B=Z\cup W,\qquad O=H\setminus B.
\] Thus \(O\) is a union of components containing cycles. In the source it is the set \nolinkurl{missing}. It describes vertices omitted from the finite boundary description. These vertices remain present in the drawing and in every required nonincidence test.

Let \(s=|W|\), let \(r\) be the number of tree components, and let \(e\) be the number of direct edges between pins. Each tree on \(s_i\) vertices has \(s_i+2\) edges to pins, since its vertices have degree three and its internal edges number \(s_i-1\). Each pin has two slots after the edge to the deleted graph has been removed. Therefore \[
 |\delta(O)|=2|Z|-s-2r-2e. \tag{5.1}
\] If \(O\ne\varnothing\), its side contains a cycle and its complement contains \(D\). Hence \[
 s+2r+2e\le2m-11. \tag{5.2}
\] If \(O=\varnothing\), all slots are consumed and \[
 2n=2m-4+s,\qquad
 n=2m-5-r-e\le2m-6. \tag{5.3}
\] For the priority quadrangle use its actual ten vertices and six pins in (5.1).

These identities explain why the boundary problems at short lengths are finite even when the complete graph has arbitrarily many vertices.

\subsection{Relative rank}\label{relative-rank}

The key extension theorem is stronger than the assertion that the exterior has a legal drawing.

\begin{lemma}[Relative rank]\label{lem:relative}
For the choice of deletion above there exists a legal rational placement \(q\) of \(H\) such that, for every assignment \(b_{ij}=b_{ji}\) to exterior edges having at least one endpoint in \(O\), the equations
\[
 v_i\cdot q_j+q_i\cdot v_j=b_{ij},
 \qquad v_i=0\quad(i\in B) \tag{5.4}
\]
are solvable over \(\mathbb Q\).

Here the first equation is imposed only on the indicated edges. No assertion of independent variation of arbitrary pin coordinates is made.
\end{lemma}

The reason for retaining the trees is now visible. A tree of \(s_i\) internal vertices and \(s_i+2\) contacts imposes \(2s_i+1\) equations on \(2s_i\) projective degrees of freedom. Treating its boundary values as unrestricted would generally be incorrect.

We describe the proof mechanism for Lemma~\ref{lem:relative}, whose short exceptional cases form a substantial part of the argument. The following is an outline of the reductions; the full case splits and their rank witnesses are the checked development identified below.

For a cyclic component of \(O\), any dependence among the rows in (5.4) propagates along its trivalent vertices as in Lemma~\ref{lem:stress}. It suffices to break a dependence on one ring and then enlarge the set of controlled vertices by peeling. If at a ring vertex the three opposite neighbours are \(a,c,d\), with \(a,c\) the ring neighbours, a useful specialisation identifies \(d\) with one of \(a,c\). This makes the corresponding local relation lose one of its coefficients. The folded graph must admit the required sparse construction. In particular a four-step return between the identified ends is a genuine obstruction to that fold.

The formal proof builds the folded placement only when the return test permits it. Linear elimination on the remaining connected ring then gives full rank. The resulting possibly degenerate assignment is used to prove a nonzero minor, which is transferred back to a legal assignment by polynomial interpolation.

For a shortest theta of length at least eleven, the simultaneous obstructions encountered by this procedure contain a \(333\) or \(244\) theta. Minimality rules both out. A potentially different \(155\) pattern is handled by the choice of a boundary vertex in the peeled graph. This proves the long relative-rank assertion.

For the short deletions one must treat the actual obstruction to the fold. Suppose rank fails on a component \(J\). Peel to a critical exterior \(K\), and write \(T\) for the vertices of \(J\) still trivalent in \(K\). The obstruction persists for every appropriate nonempty subset of \(T\) at every intermediate peel stage. A successful rank construction there would extend back through the deleted vertices.

The critical argument has the following steps.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  Two disjoint minimal rings are impossible. Minimality forces the remaining deficient vertices to connect the rings. A permitted extra incidence followed by reconstruction gives a rank witness unless there is a short return through the trivalent vertices. The forced returns contradict disjointness of the rings.
\item
  Positive cycle excess is also impossible. In the notation of the formal reduction, every \(S\subseteq T\) satisfies \(\delta(S)\ge |S|\). To see the counting obstruction, a failure would allow a ring to survive after the removal of either neighbour of a deficient vertex. The deficient vertices consequently pair the ring contacts. The remaining trivalent vertices within \(T\) number at most two. For the set of paired contacts not adjacent to these exceptional vertices, the forced-return argument excludes edges to its mate set. Counting directed edges then forces a nonempty closed part missing the exceptional vertices, contradicting connectedness.
\item
  It follows that \(T\) has a unique minimal ring. A longer ring forces either the fully paired case or an attached forest with an impossible boundary count. The proof uses actual restorations of the peeled exterior, since a rank obstruction in an isolated ring need not persist after restoration.
\item
  In the six-ring case the polarity and cut counts force six deficient vertices, three of either polarity, each attached to a different ring position. An off-ring attachment forces the corresponding fans. In the no-priority case this supplies a priority quadrangle, contradicting the choice of deletion. In the one-colour boundary case the fan and cut inequality are incompatible.
\item
  The last possibility consists of three adjacent pairs of deficient vertices. Give the two classes of ring labels the vectors \(e_0,e_1,e_2\), indexed so that opposite labels are adjacent exactly when the indices differ. For the two pins at index \(i\), take the sum and the difference of the two other basis vectors. The relative differential can be solved explicitly. Its ring equations are \(X_{ij}+Y_{ji}=b_{ij}\) for \(i\ne j\), its spoke equations prescribe sums in the \(X\)-rows and differences in the \(Y\)-rows. The inverse uses division by two. This destroys the final possible dependence over \(\mathbb Q\).
\end{enumerate}

The proof uses the cyclic-cut hypothesis and the actual polarity restrictions in steps 2--4. Neither the pin graph alone nor a generic assumption on the exterior would justify these steps.

\begin{sloppypar}\textbf{Formal correspondence.} \nolinkurl{Config.Lift.Short.at_collision},\allowbreak{} \nolinkurl{ring_sample},\allowbreak{} \nolinkurl{full_rank},\allowbreak{} \nolinkurl{Route.rank},\allowbreak{} \nolinkurl{Route.short_rank},\allowbreak{} \nolinkurl{Route.quadrangle_rank},\allowbreak{} \nolinkurl{Route.theta_rank},\allowbreak{} \nolinkurl{Route.rank_choice},\allowbreak{} together with the critical, paired-ring and hexagon developments. The final opposite-pair calculation is \nolinkurl{Triangle.chart} and \nolinkurl{Triangle.solve} in the short-rank development.\end{sloppypar}

\subsection{From relative rank to a rational specialisation}\label{from-relative-rank-to-a-rational-specialisation}

We need the following consequence.

\begin{lemma}[Specialisation]\label{lem:specialise}
Suppose \(F\) is a polynomial in the coordinates of \(B\), nonzero at an assignment of \(B\) obtainable by reverse construction. Then \(F\) is nonzero at some legal rational drawing of the entire exterior \(H\). Finitely many individually achievable strict polynomial conditions on \(H\) can be achieved simultaneously.
\end{lemma}

\begin{proof}
Start with a legal exterior \(q\) satisfying Lemma~\ref{lem:relative}. Interpolate its retained coordinates to the reverse-built test assignment by polynomial curves respecting the retained incidences. Free choices can be interpolated directly, and forced crosses can be formed from the interpolated choices with the necessary scalar factors.

Let \(d\) bound the degree of the resulting polynomial \(F\) along this curve. Correct the exterior incidence errors successively in orders \(t,t^2,\ldots,t^d\), keeping the retained coefficients fixed. At each step the coefficient of the error to be removed is an instance of (5.4). This produces polynomial data satisfying all exterior incidences to order \(d+1\).

Now use the ordinary reverse peeling of \(H\) to straighten the approximate solution into an exactly incident curve that agrees through order \(d\). The old drawing at \(t=0\) is legal, so the relevant pivots are nonzero there. The composed polynomial test cannot vanish identically, since its first \(d+1\) coefficients agree with those of a polynomial of degree at most \(d\) which is nonzero at the original trial. Outside finitely many exceptional rational parameter values all strict conditions hold.

For simultaneous tests, use the same reverse-construction interpolation between two legal placements and preserve the earlier nonzero tests while adding the next. Induction gives the finite intersection assertion. 
\end{proof}

This argument is valid over the rationals. In particular it does not infer rational points merely from real smoothness.

\begin{sloppypar}\textbf{Formal correspondence.} \nolinkurl{Config.Lift.Rank},\allowbreak{} \nolinkurl{interpolate},\allowbreak{} \nolinkurl{approximate},\allowbreak{} \nolinkurl{straighten},\allowbreak{} \nolinkurl{dominant},\allowbreak{} \nolinkurl{host_transfer},\allowbreak{} \nolinkurl{intersect} and \nolinkurl{Route.specialize} in \nolinkurl{Exterior.lean} and the shortest-theta development.\end{sloppypar}

\section{Rationally completing a theta}\label{rationally-completing-a-theta}

Fix a legal exterior. On one arm write the successive pin vectors as \(u_1,\ldots,u_k\). If the first pole has vector \(x\), the internal vectors can be chosen recursively as \[
 x_0=x,\qquad x_i=u_i\times x_{i-1}. \tag{6.1}
\] These equations realize the spoke and the edge to the previous position. The final vector \(X_j(x)\) is linear in \(x\). For a direct arm put \(X_j(x)=x\).

Write \(X(x)\) for the matrix whose rows are the three terminal vectors. The remaining pole \(y\) must satisfy \[
 X(x)y=0.
\] Thus the closing equation is the ternary cubic \[
 F(x)=\det X(x)=0. \tag{6.2}
\] When \(X(x)\) has rank two, a nonzero row cofactor gives \(y\).

At a legal completion all intermediate crosses have the requisite pivots. Eliminate the two equations determining each intermediate vector in a projective chart. Eliminate two further equations at \(y\). The remaining scalar equation is (6.2), up to a nonzero factor. A nonzero derivative of \(F\) in an \(x\)-direction makes this final equation independent. The locked exterior calculation and the stress propagation lemma give independence of all the real incidence differentials.

It remains to produce rational points on (6.2) satisfying the rank, derivative and nonincidence requirements simultaneously. Merely observing that the cubic contains some rational points would not suffice. For instance, the first pin of an arm is a zero of \(F\), but it collapses that arm in (6.1).

\subsection{Secants and a rational return sequence}\label{secants-and-a-rational-return-sequence}

Write \(D(x,z)=dF_x(z)\). If \(F(x)=F(z)=0\), expansion of the cubic gives a further zero \[
 S(x,z)=D(z,x)x-D(x,z)z. \tag{6.3}
\] All operations are homogeneous polynomial operations.

The first pins \(u,v\) of two nonempty arms are known zeros. Use the composition of the two secant maps with \(u,v\). A seed is supplied by the first pin of the third arm when that arm is nonempty. In the direct-arm case two explicitly chosen tangent constructions supply the seed. A fixed positive number of secant pairs constitutes one return step.

The following elementary return calculation avoids any appeal to a uniform elliptic-curve torsion theorem.

\begin{lemma}[Rational return]\label{lem:return}
Let \(p\ge5\) be a prime, \(R=\mathbb Z_{(p)}\), and let \(f\) be a two-coordinate rational map regular on the residue class \(pR^2\), mapping it into itself. Suppose
\[
 f(0)=p d,\qquad A=Df(0)\pmod p,\qquad \delta=d\bmod p.
\]
If for some positive integer \(h\)
\[
 A\delta=\delta,\qquad h\delta\ne0,\qquad
 A^h=I+N,\quad N^2=0, \tag{6.4}
\]
then
\[
 f^{hp^j}(0)=p^{j+1}b_j,\qquad
 b_j\bmod p=h\delta
 \quad(j\ge0). \tag{6.5}
\]
In particular the displayed iterates are pairwise distinct.
\end{lemma}

Here regularity can be expressed by an arithmetic circuit using addition, multiplication and reciprocals whose denominators are units throughout the residue class. The construction below takes place on just such a chart.

\begin{proof}
The first order expansion gives the base case by summing the successive displacements modulo \(p^2\), using \(A\delta=\delta\).

For the induction step put \(g=f^{hp^j}\), \(t=p^{j+1}\), and suppose \(g(0)=tb\). The first-order matrix of \(g\) modulo \(p\) is \(I+N_j\), where \(N_j^2=0\), and \(N_j\bar b=0\). For \(j>0\) this follows directly by taking \(p\)-powers of \(I+N\).

Expand \(g(tz)\) one order beyond the leading displacement. In the iteration of \(g\), the leading displacement at step \(i\) is \(i\bar b\). The next coefficient obeys a recurrence of the form
\[
 c_{i+1}=c_i+N_jc_i+i\alpha+i^2\beta,\qquad c_0=0
\]
over the residue field. The linear term includes the first-order matrix correction, and the quadratic term is the second-order Taylor correction. Summing first after applying \(N_j\), then before applying it, gives \(c_p=0\). Explicitly, the relevant sums reduce to multiples of \(p\) after clearing factors of \(2,3,4\), which are units modulo \(p\).

Consequently \(g^p(0)=ptb'\) with \(\bar b'=\bar b\). This proves (6.5) by induction. Its leading residue is nonzero, so the two-coordinate displacements have strictly increasing \(p\)-adic orders. 
\end{proof}

The chart conditions can be verified using just evaluations modulo \(p^2\). For the two coordinate unit vectors \(e_i\), calculate \[
 f(0)\equiv pd,\qquad f(pe_i)-f(0)\equiv p A e_i\pmod {p^2}. \tag{6.6}
\] The denominator and inverse tests verify these congruences in \(R\). The regularity expansion justifies interpreting the second congruence as a derivative test. Thus no floating-point rank or elliptic-curve computation is needed.

For example, the basic \(333\) trial uses four secant pairs, \(p=17\), \(h=16\), and has \[
 \delta=\binom13,\qquad
 A=\begin{pmatrix}4&16\\9&15\end{pmatrix}\pmod {17}.
\] Indeed \(A\delta=\delta\), and \(A\) has trace \(2\) and determinant \(1\) modulo \(17\). Hence \((A-I)^2=0\), and (6.4) holds. The explicit trial also checks invertibility of the normalisation denominator at the seed and both displaced inputs. The same local arithmetic ensures that normalisation is available throughout the residue class.

The global source uses the projective trace of these secant pairs. The affine return map is used only on its certified unit chart. Separation of the normalised iterates implies projective separation of the corresponding homogeneous vectors.

\begin{sloppypar}\textbf{Formal correspondence.} \nolinkurl{PReturn.Jet},\allowbreak{} \nolinkurl{Chart},\allowbreak{} \nolinkurl{Test},\allowbreak{} \nolinkurl{corr},\allowbreak{} \nolinkurl{vectorCorr},\allowbreak{} \nolinkurl{gain},\allowbreak{} \nolinkurl{grows},\allowbreak{} \nolinkurl{distinct},\allowbreak{} \nolinkurl{PReturn.Rational.Reg},\allowbreak{} \nolinkurl{finiteDeriv},\allowbreak{} \nolinkurl{certified},\allowbreak{} \nolinkurl{PReturn.Sec.sec_zero},\allowbreak{} \nolinkurl{tangent_zero},\allowbreak{} \nolinkurl{trace_zero},\allowbreak{} \nolinkurl{Link.rich} and the literal \nolinkurl{case333_0_link},\allowbreak{} \nolinkurl{case333_0_table} in \nolinkurl{Seeds.lean.inc}.\end{sloppypar}

\subsection{Avoiding unwanted incidences}\label{avoiding-unwanted-incidences}

The return sequence has to be useful on the actual exterior. We describe the two ingredients that make this possible.

First, on a particular rational trial choose a rational line on which \(F\) has no rational zero. This is certified by taking a line parametrized by \[
 (x,y,ix+jy)
\] and checking the point at infinity and all affine parameters over an auxiliary prime field. Were there a rational zero, primitive integral coordinates would reduce to a nonzero solution modulo this prime. A rational linear factor of \(F\) would intersect the chosen line in a rational zero. The trial consequently certifies that \(F\) has no rational linear factor.

An infinite family of distinct rational points on such a cubic cannot all lie on any nonzero rational conic. A shared rational component of degree one or two would force a rational linear factor of the cubic. The formal proof uses the corresponding elementary polynomial elimination argument. In particular the six quadratic monomials evaluated on any infinite subsequence of the certified return points span a space of dimension six.

Likewise, a cubic vanishing on an infinite subsequence must be proportional to \(F\). Equivalently the cubic evaluations span dimension nine after removing the one relation supplied by \(F\). This is established by elimination against the preceding quadratic-span result. A nonzero partial derivative of \(F\), itself a quadratic, is therefore nonzero at all sufficiently late selected points.

Second, make the exterior labels variables. Every point in the homogeneous return sequence is now given by polynomial expressions in those labels. Suppose a quadratic guard \(g_q(x)\) is nonzero for some legal exterior \(q\) and some rational vector \(x\). If it failed identically on infinitely many indices of the sequence, select six such indices whose quadratic evaluation vectors are independent at the arithmetic trial. Lemma~\ref{lem:specialise} transfers the nonzero minor to a legal exterior and intersects it with the open condition \(g_q(x)\ne0\). The quadratic would then vanish on six independent evaluation vectors and still be nonzero, a contradiction.

For a cubic guard use nine independent columns together with a polynomial test of nonproportionality to \(F\). The trial establishing the latter can differ from the trial establishing the minor.

This proves eventual availability of each individual guard on an actual legal exterior. There are finitely many guards for any fixed host. Choose a common sufficiently late index, then intersect the finitely many exterior opens.

The guards fall into the following classes.

\begin{itemize}
\tightlist
\item
  Two forward positions, including the first pole, give a quadratic dot product.
\item
  An external label paired with a forward position gives a linear test, or an equivalent homogeneous quadratic test.
\item
  An external label paired with the far pole gives a quadratic test against a row cofactor of \(X(x)\).
\item
  A forward position \(U(x)\) paired with the far pole gives the cubic \(U(x)\cdot\operatorname{co}_i(X(x))\).
\end{itemize}

One can use a different cofactor for each guard. At every selected rank-two solution all nonzero cofactors represent the same far pole. Thus a successful cofactor test is a valid nonincidence test for the pole ultimately installed.

The external lists range over \textbf{every exterior vertex} of the requisite opposite polarity, including all of \(O\). At an intermediate step the only exterior label whose contact is required is the assigned pin. Every competing exterior label of that polarity is distinct from this pin. The two-dimensional image of the prefix map therefore has a nonzero pairing with that competing label. For the far pole the needed nonidentity follows by taking an invertible trial \(X(x)\), whose cofactors span the full vector space.

Finally, once all opposite-polarity pairings have their exact statuses, liveness and same-polarity separation follow from cubicity and absence of squares. A zero label would be incident with every member of the other class, and proportional labels would have the same three neighbours. This is the role of \nolinkurl{Weave.misses_suffice}.

\begin{sloppypar}\textbf{Formal correspondence.} \nolinkurl{Avoid.Trial.no_line},\allowbreak{} \nolinkurl{Avoid.guarded},\allowbreak{} \nolinkurl{Span.fromSafe},\allowbreak{} \nolinkurl{Sweep.clear_one},\allowbreak{} \nolinkurl{Cubic.unique_mod},\allowbreak{} \nolinkurl{independent9},\allowbreak{} \nolinkurl{restricted},\allowbreak{} \nolinkurl{clear_cubic},\allowbreak{} \nolinkurl{Window.deliver},\allowbreak{} the \nolinkurl{RationalHost} chart and packet results, \nolinkurl{Weave.misses_suffice}.\end{sloppypar}

\section{The unbounded-length construction}\label{the-unbounded-length-construction}

The reduction to finitely many small arithmetic trials at arbitrary arm lengths deserves separate explanation.

\subsection{No retained trees at length at least fourteen}\label{no-retained-trees-at-length-at-least-fourteen}

Suppose \(W\ne\varnothing\). A finite forest has either an isolated vertex or a leaf whose neighbour has a free pin contact or another leaf neighbour. This follows by peeling the forest once and taking an extremal vertex of the remaining forest.

In the first two alternatives there is an exterior tripod with three paths of lengths \(2,2,d\), where \(2\le d\le3\), ending in three distinct internal theta positions. The distinctness follows from simplicity and the square prohibition. The pairwise returns and the connected-set bound of Section 4 produce a theta of at most fourteen edges.

In the sibling-leaf alternative there are four distinct pins. Each pair from one leaf gives a return of length four, and pairs across the two leaves give returns of length six. If any three contacts lie on a single arm, their span is at most six, again giving a theta of at most fourteen edges.

For \(m\ge15\), every arm of length at least five must be touched by each leaf, since a four-return missing such an arm would bound its length by four. On the longest arm the two contacts are within four of both poles and have even separation. The bounds force separation two and arm length at most six. The same argument applies to the second longest arm. The two contacts from each leaf thus give two short connections to the other leaf, yielding a connected set outside the first leaf that contains all three of its neighbours and contradicts minimality.

At exactly fourteen edges the shapes in decreasing order are \(842\), \(662\) and \(644\). The residual leaf test has only 55 possible unordered pairs of the eleven slots for each shape. Its checked table is

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1304}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1739}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Shape
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Pairs retained
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Pairs rejected
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Isolated vertex rejections
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Stem contact rejections
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Sibling rejections
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
842 & 9 & 46 & 81 & 72 & 46 \\
662 & 5 & 50 & 45 & 45 & 8 \\
644 & 12 & 43 & 108 & 108 & 78 \\
\end{longtable}

An \(842\) leaf with a stem contact must use the unique permitted pair, while siblings are impossible. In the other shapes the stem contact is impossible and the possible sibling contacts use a fixed set of four pins. Taking two extremal vertices of the once-peeled forest now forces either a square or a certified shorter theta. Small trees are covered by the same isolated, stem and sibling tests.

Consequently \(W=\varnothing\) in every length at least fourteen.

\subsection{The pin graph and padding}\label{the-pin-graph-and-padding}

A direct pin edge produces an exterior return of length three. On different arms, the five old segments of Section 4 then have length at most three. The parity restrictions force \(m\le13\).

On the same arm a three-return must have gap exactly three, and the other two arms must both have length three. Overlapping intervals are excluded by a shorter theta. Thus every arm is an ordered concatenation of singleton pins and disjoint four-position blocks, the first and fourth pins in each block being incident. There are no further pin edges.

Let \([u]\) denote the operator \(v\mapsto u\times v\). The identity \[
 [x][u][x]=-(x\cdot u)[x] \tag{7.1}
\] permits padding an arm without changing its total operator. In particular, choosing \(x\cdot u=-1\) inserts two steps. For live \(x,y\), choose \(u,t\) with \[
 x\cdot u=-1,\qquad u\cdot t=0,\qquad y\cdot t=-1.
\] The sequence \(x,u,x,y,t,y\) then acts as \(x,y\), and the inserted four-position block \(u,x,y,t\) has its required end incidence.

The induction on the ordered block word also accommodates prescribed ends and intervening singletons. It reduces the arithmetic to four checked trial shapes \(333,244,155,335\). A direct arm is placed last, and where necessary the physical order is reversed on all arms together. The first marks and the total operators agree with the chosen trial. Hence the entire secant construction, including the seed, is transported by the identity of the return sequences.

The repeated marks in these trials are permissible because this step proves polynomial nonidentities. They are never installed as a final drawing of the host.

\subsection{Internal nonincidences on long arms}\label{internal-nonincidences-on-long-arms}

There are arbitrarily many forward positions, so a fixed small drawing cannot certify all their nonincidences.

For a pair of nonconsecutive positions, choose a separate trial colouring the successive vectors by coordinate axes. Neighbouring colours differ. Assign the transition from \(e_i\) to \(e_j\) the mark \(e_i\times e_j\). The resulting cross maps the first vector to the second. The four-position condition is implemented by requiring different unordered transition pairs at the two ends of the block, giving orthogonal marks. The elementary colouring induction makes the two tested vectors equal, with pairing one. This proves the required nonidentity for that particular pair.

For a forward prefix \(U\) and the far pole, suppose instead that all the cofactor cubics \[
 U(x)\cdot\operatorname{co}_i(X(x))
\] were proportional to \(F(x)\). Cramer's rule would give a constant linear combination of the three row maps equal to \(U\). Evaluate at the first pin of the corresponding arm. Both \(U\) and the full row of that arm vanish there, whereas the two other rows are independent. Their two coefficients must vanish. The remaining equality would identify the images of a proper prefix and the full arm. These images are different carrier planes. This is impossible. The pole-pole guard when the third arm is nonempty has its own terminal trial.

The varying-sequence and specialisation lemmas now give simultaneous avoidance on the actual graph, irrespective of the number of positions. This proves Theorem~\ref{thm:large} for all \(m\ge14\).

\begin{sloppypar}\textbf{Formal correspondence.} \nolinkurl{Collar.clear},\allowbreak{} \nolinkurl{Ends.fourteen},\allowbreak{} \nolinkurl{Collar.no_trees14},\allowbreak{} \nolinkurl{Padding.middle},\allowbreak{} \nolinkurl{Padding.actual},\allowbreak{} \nolinkurl{Aligned.track},\allowbreak{} \nolinkurl{Bough.actual},\allowbreak{} \nolinkurl{Bough.choices},\allowbreak{} \nolinkurl{Bough.grid},\allowbreak{} \nolinkurl{Gable.proper},\allowbreak{} \nolinkurl{Gable.beyond},\allowbreak{} \nolinkurl{Bough.between},\allowbreak{} \nolinkurl{Bough.fill} and \nolinkurl{Config.Lift.Bridge.all_long}.\end{sloppypar}

\section{Exceptional and bounded configurations}\label{exceptional-and-bounded-configurations}

The remaining cases are presented as an exposition of the certified reductions and their checked terminal witnesses. They use the same distinction between a finite boundary description and the actual host. At a geometric terminal the drawing is constructed on the actual exterior and all omitted-label guards are restored. At a complete finite host terminal the certificate instead checks the entire incidence table and supplies a one-flag velocity witness.

\subsection{Priority quadrangles}\label{priority-quadrangles}

Write the four corners as \(v,t,x,z\) and their six sides in the order \(vx,tx,vz,tz,vt,xz\). Write \(I,J,K,M,P,W\) for the corresponding six external marks.

Take \[
 v=(1,u,u^2),\qquad
 X(t)=(v\times I)\times(t\times J),\qquad
 Z(t)=(v\times K)\times(t\times M).
\] The last condition is \[
 F(t)=W\cdot(X(t)\times Z(t))=0.
\] Since \(X(v)\) and \(Z(v)\) are multiples of \(v\), the binary quadratic on \(sv+rP\) has the form \[
 srB+r^2F(P),
\] where \[
 B=W\cdot\bigl(X(v)\times Z(P)+X(P)\times Z(v)\bigr).
\] The second root is therefore \(t=F(P)v-BP\).

The closing derivative in the direction \(t'=v\), together with the incidence equations at the remaining vertices, supplies the stress test. The regular trials check this derivative, all internal misses, three corner positions and two positions of every side through its mark. An exterior line cannot contain three independent corner samples, and an exterior point different from a side's mark cannot lie on both independent positions of that side. This gives the mixed nonidentities.

All six marks have one polarity. If \(A\) denotes the number of retained tree vertices of that polarity and \(r\) the number of trees, counting gives \(s=3A+r\). The cut bound gives \(A+r\le2\). The result is an empty exterior forest, one or two isolated triple centres, or a four-vertex star with its six pin contacts.

With the fixed side order, the regular test covers \[
 1+20+90+15=126
\] systems. The ten remaining pairs of triple centres reduce by actual quadrangle symmetries to two cases.

\begin{itemize}
\tightlist
\item
  In the disjoint case, a corner with only two useful positions is protected by checking that their carrier misses every retained pin. The cut-six argument excludes the possible hidden early contacts of an omitted line. The two-position test consequently extends to all omitted labels.
\item
  In the intersecting case one side is stationary. Label the two retained lines \(pab\) and \(pcd\), and let the sixth pin be \(q\). An exterior deformation varies \(a,b,c,d\) along their other actual carriers, reconstructing the two lines and their meeting point \(p\). A direct homogeneous Desargues calculation identifies the stationary side with \[
  q\times\bigl((a\times c)\times(b\times d)\bigr).
  \] The possible coincidences among the other carriers are constrained by the cyclic-cut bound. The pencil deformation makes this side avoid each required external point while preserving all exterior flags. Polynomial intersection makes the choices simultaneous.
\end{itemize}

The actual exceptional systems are the four disjoint pairs \((3,18),(4,17),(6,15),(7,14)\) and the six two-element subsets of \(\{3,7,15,17\}\), with the triples indexed in lexicographic order on the six pins.

\begin{sloppypar}\textbf{Formal correspondence.} \nolinkurl{Route.quadrangle_rank},\allowbreak{} \nolinkurl{Kite.regularFour} through the \nolinkurl{Bridge.regularFour} endpoint, \nolinkurl{Shield.confined},\allowbreak{} \nolinkurl{Face.pencil},\allowbreak{} \nolinkurl{Bridge.exceptionalFour},\allowbreak{} \nolinkurl{completeFour},\allowbreak{} and the linked \nolinkurl{Config.Lift.LaurelIrisBridge.priorityStrong}.\end{sloppypar}

\subsection{Length nine}\label{length-nine}

Every theta of at most nine edges is \(333\). The argument first searches for an admissible nonstrip occurrence in the entire graph. If the local continuation rules persist everywhere, they yield a closed strip with a return permutation on three marks. This is a whole-graph assertion.

The strip construction starts from six order-sixteen certificates, one for each return permutation. A projection step can be subdivided by four new points and four new lines using \[
 H(p)=p+t(p\cdot C)Y,\qquad
 H^*(\ell)=(1+tY\cdot C)\ell-t(Y\cdot\ell)C.
\] Choose \(Y\) off the old lines and the finitely many prohibited joins. The map fixes the old output marks on \(C\). Applying it to the moving projection centre and its lines and inserting the new carrier achieves the longer strip. The free parameter avoids finitely many linear exceptions. A one-flag motion away from the insertion remains valid after extending the velocities by zero. This gives all orders \(4(4+k)\) in this strip family.

For the other occurrences, a perfectly matched boundary allows an actual change of the two centres. The remaining normalised description has seventeen tags. Tags \(0\) through \(5\) use the woodless construction. Tags \(6,12\) are discharged after the proved redirect. Tags \(8,10,14,15,16\) use the secant-return construction.

For tags \(7,9,11,13\), the retained incidences force a line of cubic zeros. In suitable arm order put \(v=A_0+tA_1\), and take the additional known zero \(z\) to be \(B_0\times B_2\) or \(A_2\) as dictated by the incidence table. Both zeros are proved from the actual legal exterior. Equation (6.3) then supplies a rational section. The four programs check the derivative, all seven internal misses and the motion determinants. The cofinite parameter argument gives all mixed guards.

\begin{sloppypar}\textbf{Formal correspondence.} \nolinkurl{Config.Redirect.cases_remaining},\allowbreak{} \nolinkurl{Strip.all_strips},\allowbreak{} \nolinkurl{Strip.twisted_strong},\allowbreak{} \nolinkurl{CaseTable.ranked333},\allowbreak{} \nolinkurl{Braid.reduced},\allowbreak{} \nolinkurl{Bloom.force},\allowbreak{} \nolinkurl{Bloom.onLine},\allowbreak{} \nolinkurl{Bloom.deploy},\allowbreak{} \nolinkurl{Bloom.conclude},\allowbreak{} and \nolinkurl{Bridge.strong333}.\end{sloppypar}

\subsection{Length ten}\label{length-ten}

The only shape is \(244\). In the absence of a priority quadrangle there are seven distinct pins. Five have the polarity of the poles and two the opposite polarity.

For nonempty \(O\), (5.2) gives \(s+2r+2e\le9\). Polarity, valency and the shortest-theta tests sharpen the possible forest sizes to \[
 s=0,1,2,3,4,5,7.
\] There are only four possible direct pin contacts in the ordered labelling, namely \[
 (10,14),\ (11,13),\ (11,15),\ (12,14).
\]

At size four the remaining forest is a three-vertex path and an isolated triple centre. At size five one distinguishes two components and a single tree. At size seven there is one tree and no direct chord. The single-tree arguments label the two polarity classes explicitly and reconstruct all their rows. They preserve the actual induced adjacency relation, including the nonedges between pins.

One exceptional fully paired woodless patch explains the need for this care. Its sixteen visible vertices have boundary at most six. Two external vertices meeting the patch twice, or one meeting it three times, would produce a forbidden smaller cyclic cut. Among the arm and pole symmetries one may therefore choose an orientation with the needed clear exterior contact. Adjoining that contact yields a second shortest \(244\) in the original graph, with a singleton retained tree. The new retained set and its mixed guards are then certified. The change of theta is made on actual labels.

If \(O=\varnothing\), (5.3) and \(n\ge14\) force \(n=14\). The resulting complete-board calculation is described below.

\begin{sloppypar}\textbf{Formal correspondence.} \nolinkurl{Bridge.assembledLeaves},\allowbreak{} \nolinkurl{Crown.fromLeaves},\allowbreak{} \nolinkurl{Crown.nonempty244},\allowbreak{} \nolinkurl{Crown.ten},\allowbreak{} \nolinkurl{Reed.turn},\allowbreak{} \nolinkurl{Oak14.strong244},\allowbreak{} \nolinkurl{Bridge.book244} and \nolinkurl{Bridge.completeTen}. The eight entries of \nolinkurl{assembledLeaves} are \nolinkurl{allDry244},\allowbreak{} \nolinkurl{single244},\allowbreak{} \nolinkurl{two244},\allowbreak{} \nolinkurl{three244},\allowbreak{} \nolinkurl{four244},\allowbreak{} \nolinkurl{fork244},\allowbreak{} \nolinkurl{treeFive244},\allowbreak{} \nolinkurl{seven244}.\end{sloppypar}

\subsection{Length eleven}\label{length-eleven}

The two shapes are \(155\) and \(335\). At orders fourteen and fifteen there is a direct complete-board proof. At the larger orders use the eight-pin exterior.

For nonempty \(O\), the initial bound is \(s+2r+2e\le11\). The absence of a shorter theta prohibits every isolated tree vertex. The two colour classes of the wood obey the sharper degree restrictions used in the terminal reduction.

The cases through five vertices use the empty, light, four-vertex and five-vertex constructions. For at least six vertices the actual alternatives are

\begin{itemize}
\tightlist
\item
  six vertices and two components,
\item
  six vertices in one tree, with at most one direct pin chord,
\item
  eight vertices in one tree, with no direct pin chord.
\end{itemize}

The balanced six-vertex tree has four ordered matrices, representing the path, the two orientations of the fork of arm lengths \(1,2,2\), and the double star. In the eight-vertex case exactly one pin of each colour is doubled, and all the corresponding leaves meet that pin. The marked reduction retains 25 ordered entries across eighteen matrices.

The eight-vertex argument either constructs the drawing or exhibits another shortest theta of length eleven on the same graph, for which the omitted set is empty or the retained wood has at most seven vertices. This makes the reduction terminating. There is no indefinite appeal to choosing a better marking.

With \(O=\varnothing\), (5.3) bounds \(n\) by sixteen. The only remaining order after the two lower-order theorems is sixteen. The two marked families are covered by the certified order-sixteen boards.

\begin{sloppypar}\textbf{Formal correspondence.} \nolinkurl{Config.Narrow.strong14},\allowbreak{} \nolinkurl{Config.Slender.strong15},\allowbreak{} \nolinkurl{Holly335.twoDoubles},\allowbreak{} \nolinkurl{Holly551.twoDoubles},\allowbreak{} \nolinkurl{Orchid335.whole},\allowbreak{} \nolinkurl{Orchid551.whole},\allowbreak{} \nolinkurl{Senna335.singleSixWood},\allowbreak{} \nolinkurl{Senna551.singleSixWood},\allowbreak{} \nolinkurl{Willow335.resolveEight},\allowbreak{} \nolinkurl{Willow551.resolveEight},\allowbreak{} \nolinkurl{Sage.resolve},\allowbreak{} \nolinkurl{Bridge.givenEmptyEleven},\allowbreak{} \nolinkurl{Crown.forest11},\allowbreak{} \nolinkurl{Oak16.strong155},\allowbreak{} \nolinkurl{Oak16.strong335},\allowbreak{} \nolinkurl{Bridge.sixteenEleven}.\end{sloppypar}

\subsection{Lengths twelve and thirteen with omitted vertices}\label{lengths-twelve-and-thirteen-with-omitted-vertices}

For either length the finite boundary description can be obtained by rooting each retained tree at a centre balancing its terminal occurrences. Count repeated occurrences before identifying equal pin labels. If the three rooted child branches have respectively \(a\le b\le c\) internal vertices, the centre condition gives \[
 c\le a+b+1.
\] Together with (5.2) this gives a finite recursive grammar. Each rejection uses an exhibited noninjectivity at a common parent, a parity contradiction, a square, or a shorter theta supported on positive edges. Surviving trees carry their actual leaf labels. Cubic saturation proves the entire induced adjacency equivalence at the terminal.

The resulting counts are as follows.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Shape
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Certified boundary alternatives
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(246\) & Empty pin graph, one direct contact, seven single trees. Nine geometric programs. \\
\(444\) & 238 ordered descriptions, comprising the empty forest, 171 single trees, 48 ordered pairs and 18 ordered triples. \\
\(157\) & One description. \\
\(337\) & Four descriptions, one empty and three with a direct pin edge. \\
\(355\) & Empty forest, two possible single direct contacts and 24 centred trees. \\
\end{longtable}

In the \(246\) reduction the checker uses 104 child codes and 40 first-child rows, with 2,686 pair and 894 triple rejection certificates. Its nine programs test all eighteen internal nonincidences.

For \(444\), the wider grammar uses 552 child codes, 102 first-child rows, 30,207 pair rejections, 31,923 centre rejections and 2,855 concatenation rejections. The 238 arithmetic descriptions require 3,570 direct-dot tests and 714 cofactor comparisons. This is the full thirteen-slot bound from (5.2).

In \(355\) the 24 centred trees consist of four six-vertex, sixteen eight-vertex and four ten-vertex trees. Two trees would cost at least sixteen slots, exceeding the available fifteen. Coexistence of a direct chord with a retained tree is explicitly rejected. The positive-tree alternatives are essential here.

All length-thirteen programs have twelve theta vertices, split equally between the two polarities. Of the 36 opposite-polarity pairs, thirteen are flags and the other 23 require nonincidence tests. The guard mechanism of Section 6 also treats the entire actual exterior.

\begin{sloppypar}\textbf{Formal correspondence.} \nolinkurl{Weave.boundary},\allowbreak{} \nolinkurl{Weave.Each.centres},\allowbreak{} \nolinkurl{Glade.classify},\allowbreak{} \nolinkurl{Glade.woods},\allowbreak{} \nolinkurl{Glade.reflect},\allowbreak{} \nolinkurl{Glade.land},\allowbreak{} \nolinkurl{Glade.attach},\allowbreak{} \nolinkurl{Maple.proof444},\allowbreak{} \nolinkurl{Maple.complete444},\allowbreak{} \nolinkurl{Maple.allReady},\allowbreak{} \nolinkurl{Maple.land},\allowbreak{} \nolinkurl{Fringe.actual157},\allowbreak{} \nolinkurl{Fringe.actual337},\allowbreak{} \nolinkurl{Window.deliver},\allowbreak{} \nolinkurl{Bridge.strong157},\allowbreak{} \nolinkurl{Bridge.strong337},\allowbreak{} \nolinkurl{Bridge.cyclic246},\allowbreak{} \nolinkurl{Bridge.cyclic444},\allowbreak{} \nolinkurl{Bridge.cyclic355}.\end{sloppypar}

\subsection{Complete-host certificates}\label{complete-host-certificates}

When \(O=\varnothing\), or when an independent small-order reduction is cheaper, the checker works with the complete host.

A partial table means an embedding of specified flags in the host by independent injections of the two label sets. At an unsaturated pivot choose the next neighbour or the remaining members of a triple. The checker includes all admissible names, including fresh names. Rejections use only certified consequences of the existing partial embedding. In particular an unfilled entry is never treated as a known nonincidence.

A useful rejection certificate consists of a vertex \(x\) and a connected list avoiding \(x\) containing three distinct neighbours of \(x\). If the list has at most \(m-3\) vertices, the first bound in Section 4 contradicts shortestness. These certificates remain valid under every extension of the positive table.

A redirect verifies full permutations and transports all known flags. At a completed cubic table, inclusion of the displayed three neighbours at every vertex implies equality of the entire relation. Complete-table certificates also allow global transposition, interpreted by projective duality.

The most substantial two marked searches have the following recorded sizes.

\begin{center}
\begin{tabular}{lrr}\toprule
Certificate count & \(14,\ 244\) & \(16,\ 155/335\)\\\midrule
Initial fronts & 65 & 21\\
Shorter-theta rejections & 20,423 & 652,859\\
Cut rejections & 10,428 & 38,464\\
Matched leaves & 9,052 & 22,817\\
Direct & 5,053 & 9,042\\
Transposed & 3,999 & 13,775\\
Target masks used & 1,800 & 547\\\bottomrule
\end{tabular}
\end{center}

The 2,347 target masks have exact coordinate and one-flag motion certificates. These are ordered search and witness counts. They are not counts of isomorphism classes.

For the small odd-arm cases, order fourteen uses four verified terminal witnesses. At order fifteen the search ends at 42 orientations of 32 frozen witnesses. The exclusion used here permits individual hexagons. It rules out two hexagons sharing the specified two-edge path, since their union would contradict the lower bound eleven on the shortest theta.

At length twelve, (5.3) gives \(n\le18\). The small-order expansion proves that at \(n\le15\) the only surviving order is fifteen and identifies a complete certified host. The checks at orders sixteen and seventeen combine the hexagon and hexagon-free alternatives. The hexagon search through order eighteen has sixteen positive terminal tables, all at order eighteen. The hexagon-free order-seventeen search has one positive terminal. At order eighteen the hexagon-free proof reduces the entire table to three underlying certified presentations, with eleven marked realisations available. Its prescribed-marking audit contains 194 actions, of which 56 are circuit exclusions and 138 are explicit bijections.

At length thirteen, (5.3) gives \(n\le20\). The expansion of a possible six-cycle rules it out in this range, leaving \(355\). The complete-host schedules at orders fourteen through twenty have respectively \(13,15,16,18,38,129,1760\) stages. Their three positive leaves occur at order twenty.

In every branch the logical direction is complete coverage of any actual admissible table followed by the certificate of its terminal image. A sample of successful drawings would establish only the second part.

\begin{sloppypar}\textbf{Formal correspondence.} \nolinkurl{Prune.test},\allowbreak{} \nolinkurl{Prune.reject},\allowbreak{} \nolinkurl{Prune.reflects},\allowbreak{} \nolinkurl{Config.Oak14.close244},\allowbreak{} \nolinkurl{Config.Oak16.close155},\allowbreak{} \nolinkurl{close335},\allowbreak{} the \nolinkurl{Cover.Finish14} and \nolinkurl{Cover.Finish16} modules, \nolinkurl{Moore.exact_host},\allowbreak{} \nolinkurl{Saturate.sixteen_seventeen},\allowbreak{} \nolinkurl{Saturate.Hex.solve},\allowbreak{} \nolinkurl{Crown.tables18},\allowbreak{} \nolinkurl{Crown.strong18},\allowbreak{} \nolinkurl{Saturate.dispatch355},\allowbreak{} \nolinkurl{Bridge.emptyTwelve} and \nolinkurl{Bridge.all_length13}.\end{sloppypar}

\section{Exhaustion and conclusion}\label{exhaustion-and-conclusion}

We now assemble the proof of Theorem~\ref{thm:large}. The eleven branches below are precisely the fields of the formal terminal proposition. Each supplies \texttt{Strong\ G} under its displayed hypotheses. The predicates in the second column are evaluated on the actual labelled host.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.15}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.35}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.50}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Field
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Case after the preceding choices
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Linked theorem
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\nolinkurl{four} & Priority quadrangle & \nolinkurl{Config.Lift.LaurelIrisBridge.priorityStrong} \\
\nolinkurl{nine} & No priority, theta length at most 9 & \nolinkurl{PortBLOOM.Config.Lift.Bridge.strong333} \\
\nolinkurl{ten} & Shortest length 10 & \nolinkurl{Config.Lift.Bridge.completeTen} \\
\nolinkurl{small14} & Order 14, shortest length at least 11 & \nolinkurl{PortNARROW.Config.Narrow.strong14} \\
\nolinkurl{small15} & Order 15, shortest length 11 & \nolinkurl{PortSLENDER.Config.Slender.strong15} \\
\nolinkurl{eleven} & Order at least 16, no priority, shortest length 11 & \nolinkurl{Config.Lift.Bridge.sixteenEleven} \\
\nolinkurl{empty} & Shortest length 12, \(O=\varnothing\) & \nolinkurl{Config.Lift.Bridge.emptyTwelve} \\
\nolinkurl{arm246} & Shortest \(246\), \(O\ne\varnothing\) & \nolinkurl{PortGLADE.Config.Lift.Bridge.cyclic246} \\
\nolinkurl{arm444} & Shortest \(444\), \(O\ne\varnothing\) & \nolinkurl{Config.Lift.Bridge.cyclic444} \\
\nolinkurl{thirteen} & Shortest length 13 & \nolinkurl{PortLENGTH.Config.Lift.Bridge.all_length13} \\
\nolinkurl{long} & Shortest length at least 14 & \nolinkurl{Config.Lift.Bridge.all_long} \\
\end{longtable}

To see that this covers every input, first decide whether a priority quadrangle exists. Otherwise construct a shortest theta and sort its arms. For length eleven split according to \(n=14\), \(n=15\) or \(n\ge16\). For length twelve split according to emptiness of \(O\), and in the nonempty case use the two possibilities in (4.1). All other lengths fall directly into a displayed branch.

This proves Theorem~\ref{thm:large}. Forgetting independence gives \(\mathcal L\), so Section 3 proves Theorems~\ref{thm:main} and~\ref{thm:rational} and Corollary~\ref{cor:real}.

The argument establishes rational existence. It makes no assertion of a polynomial bound on coordinate size, density of rational points in each real realisation component, or preservation of additional collinearities of a supplied drawing.

\section{Recognition in maximum degree three}\label{sec:recognition}

We now allow a finite simple bipartite incidence graph with
maximum degree at most three. The two classes need not have
the same size. Faithfulness still requires distinct points,
distinct lines and the full incidence equivalence of
Section~\ref{projective-coordinates-and-stresses}.
A graph is called subcubic if its maximum degree is at most three.

The results from this section through
Section~\ref{sec:weak-drawings} are additional written deductions.
They use the preceding existence and differential theorems,
together with the supplementary finite checks described below.
Their additional arguments are separate from the Lean
verification reported in Section~\ref{sec:verification}.

Write \(F,M,T\) for the Levi graphs of the Fano configuration,
the M\"obius--Kantor configuration and the nongeometric
configuration \((10_3)_4\) in the numbering of~\cite{Grunbaum}.
Write \(P,D\) for the Pappus and Desargues graphs, and
\(P^-,D^-\) for the respective graphs with one flag deleted.

\begin{theorem}[Faithful recognition]\label{thm:six}
For a finite simple subcubic bipartite graph \(G\), the following
are equivalent.
\begin{enumerate}
\item \(G\) admits a faithful real realisation.
\item \(G\) admits a faithful rational realisation.
\item \(G\) contains no induced copy of any of
\[
                    C_4,\quad F,\quad M,\quad T,\quad P^-,
                    \quad D^- .
\]
\end{enumerate}
These six graphs are precisely the minimal forbidden induced
subgraphs in this class. Recognition takes deterministic linear
time in the adjacency-list model.
\end{theorem}

In particular this answers the recognition problem
CG-Open15 of Schaefer, Cardinal and Miltzow~\cite[p.~88]{SCM}, posed by Pisanski in 2010~\cite{Pisanski2010}.
Their input is a cubic bipartite graph and the required
point--line relation is exact. Hsu~\cite[Appendix~B]{Hsu}
gives a randomised polynomial-time recognition method for
the small cyclic cut case, including graphs without four-cycles
that may have six-cycles. We will use the distinction between
recognising a component and placing it relative to another one.

\subsection{Independence and opening a flag}

Use the homogeneous incidence differentials of
Section~\ref{projective-coordinates-and-stresses}. At each
vertex any two distinct neighbour vectors are independent.
Consequently a zero coefficient in a stress propagates along
every incident edge, and hence throughout a connected component.
A nonzero stress on a connected subcubic graph requires every
degree to be three and is determined by one coefficient.
In particular every faithful drawing of a connected noncubic
subcubic graph has independent incidence rows.
See also Hsu~\cite[Section~5]{HsuFour} for this propagation
argument.

\begin{lemma}\label{lem:independent-cubic}
Suppose a connected cubic bipartite graph without a four-cycle
admits a faithful rational realisation. Unless it is \(P\) or
\(D\), it admits such a realisation with independent real
incidence differentials.
\end{lemma}

\begin{proof}
For order at most thirteen, use the witnesses of
Section~\ref{orders-through-thirteen}. We give the supplementary
rank check explicitly. For each witness form the integer
\(3n\)-by-\(6n\) homogeneous Jacobian, clearing denominators
if necessary. In the row of \(p_i\ell_j\), enter \(\ell_j\)
in the three columns of \(p_i\), and \(p_i\) in the three
columns of \(\ell_j\), with zeros elsewhere. Row reduction
modulo \(1\,000\,000\,007\), using \(1\,000\,000\,009\)
for the remaining rows of the catalogue, certifies the
following numbers of witnesses of full row rank.
\[
\begin{array}{c|rrrrr}
 n&9&10&11&12&13\\ \hline
 \text{full row rank}&2&8&31&229&2036
\end{array}
\]
The two remaining witnesses are \(P,D\), entries 5 and 12
of the catalogue. Full modular row rank gives a nonzero
integer minor. We draw no upper-rank conclusion from failure
of this test. The supplementary files supply the matrices
by construction from the same incidence masks and witness
coordinates as the census.

For order at least fourteen and cyclic edge connectivity at
least five use Theorem~\ref{thm:large}. Otherwise choose a
cyclic cut of minimum size \(k\leq4\). A cubic bipartite graph
has no bridge, by the boundary balance equation. The chosen
cut is a matching. Indeed a vertex incident with at least two
crossing edges has internal degree at most one. Moving it to
the other side preserves a cycle on each side and strictly
decreases the cut.

Start with a faithful rational drawing. Suppose there is a
nonzero stress. Apply the infinitesimal projectivity \(I+tA\)
on one side of the cut, with the inverse action on line
covectors. The internal flag derivatives vanish. Since \(A\)
is arbitrary, equilibrium gives
\[
                 \sum_{i=1}^{k}\epsilon_i w_i p_i\ell_i=0,
\]
where the signs record the side containing the point of the
crossing flag, and the \(p_i\) are columns and the \(\ell_i\)
rows. The coefficients are all nonzero. If \(U\) has columns
\(p_i\) and \(V\) has rows \(\ell_i\), it follows that
\[
                     \operatorname{rank}U+
                     \operatorname{rank}V\leq k .
\]
Both ranks are at least two, by the matching property and
distinctness. This excludes \(k=2,3\).

For \(k=4\) the four crossing points lie on a line \(A_0\)
and the four crossing lines pass through a point \(o\).
We have \(o\notin A_0\). Otherwise every crossing point
different from \(o\) would have its crossing line equal to
\(A_0\), contradicting distinctness. Boundary balance gives
two crossing points and two crossing lines on each side.

Choose a rational covector \(v\) with \(v(o)=0\) and
\(v(p)\ne0\) at one moving crossing point \(p\).
Apply on the moving side the projectivity
\[
                     S_t=I+tov,\qquad S_t^{-1}=I-tov .
\]
Every crossing line is fixed under the induced line action,
and each moving crossing point remains on its required line.
All strict conditions persist for small rational \(t\).
For \(t\ne0\) the chosen point leaves \(A_0\), while the two
stationary crossing points remain on \(A_0\). The first rank
is now at least three, contradicting the necessary rank
inequality for a nonzero stress in the new drawing.
\end{proof}

Recall that a graph is 2-degenerate if every nonempty induced
subgraph has a vertex of degree at most two. Reversing a
successive deletion order places each label after at most
two of its neighbours.

\begin{lemma}[Opening a flag]\label{lem:open-flag}
Let \(H\) be 2-degenerate, and let \(f\) be a point--line pair
outside its edge set. If \(H+f\) has a faithful rational drawing
with independent incidence differentials, then \(H\) has a
faithful rational drawing in which \(f\) is absent.
The corresponding real assertion also holds.
\end{lemma}

\begin{proof}
At the given drawing choose velocities giving derivative zero
on every flag of \(H\) and derivative one on \(f\).
Independence gives this solution over the field of the drawing.
One can work in local projective charts, since the radial
directions already annihilate the incidence derivatives.

Take a reverse deletion order for \(H\). A label with no
previous neighbour has two free coordinates. With one previous
neighbour it has one free coordinate and one determined by a
linear equation. With two it is a join or meet. Use at each step
the pivot that is nonzero at the given drawing. Distinctness of
the two neighbours guarantees an invertible system in the
last case.

Give each free coordinate the prescribed first derivative by
taking it affine in \(t\), and solve successively for the
remaining coordinates. The resulting rational functions are
regular at zero. Differentiating the defining equations in
the same order shows that their first derivatives are exactly
the chosen velocities. The equation of \(f\) has a simple zero
at zero. All previous strict conditions persist. A sufficiently
small nonzero parameter in the field of the drawing gives the
assertion.
\end{proof}

We will also use a local observation with no independence
hypothesis. Suppose \(H+f\) itself is 2-degenerate and a
distinct placement satisfies its required incidences, possibly
with additional ones. In a reverse deletion order for \(H+f\),
the later endpoint of \(f\) has at most one other previous
neighbour. Omitting \(f\), move that endpoint slightly in the
plane or its allowed pencil to break \(f\). In the pencil case
the two previous neighbours are distinct, so the forbidden
condition does not hold on the whole pencil. Continue with
the original nonzero pivots. This preserves any finite list
of previously strict conditions and works over the rationals
at a rational placement.

\subsection{Gluing and the proof of recognition}

Disjoint drawings can be combined by general rational
projective transformations. At a bridge one can move the
side containing its point so that this point goes to a
general position on the required stationary line.
The point stabiliser is transitive on the other points and
has two line orbits, the lines through the fixed point and
those avoiding it. Choosing the fixed point fresh therefore
allows every unintended cross incidence and coincidence
to be avoided.

We record the two-edge version, including the possible
incidence of the ports on one side. In a connected cubic
bipartite graph, a two-edge cut has one crossing in each
orientation. Denote the stationary ports by \(p,\ell\) and the
moving ports by \(q,m\), with required flags \(q\ell,pm\).
The two internal pairs cannot both be incident in a
square-free graph. Choose the moving side with \(q\notin m\).

Given faithful rational drawings of the two induced sides,
choose a fresh \(q'\) generally on \(\ell\) and a fresh \(m'\)
generally through \(p\), with \(q'\notin m'\).
Take \(q'\) off all other stationary lines and \(m'\) off
all other stationary points. Send \((q,m)\) to \((q',m')\).
The remaining stabiliser is the projective block group for
\(\langle q'\rangle\oplus\ker m'\). Its other point orbits
are \(m'\) and the complement of \(m'\cup\{q'\}\).
Dually, the other lines through \(q'\) form one orbit and the
lines avoiding \(q'\), except \(m'\), form the other.
No old line contains the whole first point orbit, and no
old point lies on every line of the pencil orbit. The other
orbits are open. Each unwanted contact or coincidence is
therefore a proper algebraic condition on this rational
irreducible group. They can all be avoided simultaneously.

Thus a connected square-free cubic graph with a two-edge
cut is faithfully realisable over \(\Q\) precisely when both
induced sides are. The same argument works over \(\R\).

\begin{proof}[Proof of Theorem~\ref{thm:six}]
A square violates uniqueness of the line through two distinct
points. The three small cubic obstructions are exactly the
exceptions of Section~\ref{orders-through-thirteen}.
For \(P,D\) use the following lists of line triples, with
point names given by digits.
\[
\begin{array}{c|l}
P&012,\ 345,\ 037,\ 048,\ 136,\ 158,\ 246,\ 257,\ 678\\
D&034,\ 067,\ 145,\ 178,\ 253,\ 286,\ 936,\ 947,\ 958,\ 012
\end{array}
\]
Delete the last point of the last triple in each case.
Pappus's theorem forces \(8\) onto the line through \(6,7\).
For Desargues, the triangles \(345,678\) are perspective
from \(9\), so the three corresponding side intersections
\(0,1,2\) are collinear. The remaining named incidences,
nonincidences and distinctions ensure the required
nondegeneracies. Both complete graphs are flag-transitive.
The supplementary permutations verify all 27 and 30 choices
of flag respectively, the identifications with the census,
and self-duality of the five complete configurations used here.

Suppose there is a smallest graph \(H\) avoiding the six
patterns but having no faithful rational drawing.
The gluing arguments make \(H\) connected and bridgeless.

If \(H\) is cubic, a two-edge cut is disposed of by minimality
and the preceding construction. In its absence the minimum
edge cut has size at least three. Apply the census through
order thirteen. At larger orders use the three- and four-cut
existence result of
Section~\ref{proper-induced-subgraphs-and-cuts-of-size-three-or-four}
when a cyclic cut of size at most four exists, and
Theorem~\ref{thm:large} otherwise. This excludes the cubic case.

The empty graph and singleton have faithful drawings, so \(H\) now has a degree-two
vertex \(x\). Draw \(H-x\) faithfully over \(\Q\) and insert
\(x\) as the prescribed join or meet. A coincidence with an old
label of the same class would give a square. The only possible
failures are extra incidences \(xy\). Whenever \(H+xy\)
is 2-degenerate, use the local observation following
Lemma~\ref{lem:open-flag} to destroy the contact while
retaining all strict conditions already achieved.

Suppose \(H+xy\) is not 2-degenerate. Let \(S\) induce a
nonempty subgraph of minimum degree at least three there.
Both \(x,y\) must belong to \(S\), for otherwise \(H\) has
a closed cubic component. Every vertex of \(S\) except
possibly \(y\) has all its original neighbours in \(S\).
At \(y\) at most one original edge can leave \(S\).
Thus \(|\delta_H(S)|\leq1\), forcing \(S=V(H)\) by
connectedness and bridgelessness. In \(H+xy\) every degree
is now three except possibly \(y\), which could have degree
four. Equality of the degree sums of the two classes modulo
three excludes the latter possibility. Hence \(H+xy\)
is cubic.

There is at most one such exceptional pair, since its
endpoints are the only two deficient vertices of \(H\).
Repair all other extra contacts first. If this last contact
remains, we have a faithful rational drawing of the cubic
graph \(K=H+xy\). Neither \(P\) nor \(D\) is possible for
\(K\), since \(H\) avoids \(P^-,D^-\). By
Lemma~\ref{lem:independent-cubic}, \(K\) has an independent
rational drawing. The connected noncubic subcubic graph
\(H\) is 2-degenerate, as a subgraph of minimum degree three
would be a closed cubic component. Lemma~\ref{lem:open-flag}
now opens \(xy\), a contradiction.

For minimality, a connected cubic induced subgraph in a
subcubic graph is a whole component. The graphs \(P^-,D^-\)
have respectively 18 and 20 vertices and 26 and 29 edges.
Deleting two vertices of \(D^-\) removes at least four edges,
since its two degree-two vertices are nonadjacent.
Deleting two vertices of \(T\) leaves at most 25 edges.
Also \(D^-\) and \(T\) have different edge counts.
These observations and square-freeness show that the list
is an antichain.

Finally each forbidden graph is connected and of bounded
order. Try every input vertex as the image of a fixed root
and extend along a spanning tree of the pattern. There are
at most three choices at any step. Check distinctness,
colours, adjacency and nonadjacency on the resulting
constant-size candidate. This costs constant time per root
and pattern, yielding the asserted linear bound.
\end{proof}

\begin{corollary}\label{cor:stress-minimum}
Among faithful real drawings of an affirmative subcubic graph,
the minimum dimension of the stress space is the number of
components isomorphic to \(P\) or \(D\). A rational drawing
attains the minimum. Every faithful drawing of a connected
noncubic subcubic graph has independent incidence rows.
\end{corollary}

\begin{proof}
The last assertion follows by propagation. A connected cubic
bipartite graph remains connected on deleting one edge.
Deletion makes it 2-degenerate. If a faithful drawing of
\(P\) or \(D\) had independent rows, the real version of
Lemma~\ref{lem:open-flag} would contradict its classical
forced incidence. Propagation gives stress dimension exactly
one on each such component. For the other components use
Lemma~\ref{lem:independent-cubic} and combine the drawings by
general rational projectivities. The stress dimensions add.
\end{proof}

\begin{corollary}[A single unrestricted flag]\label{cor:forced-flag}
Let \(K\) be subcubic, and let \(f\) be one of its edges.
Suppose a distinct real placement exists with the exact
status of every point--line pair except that \(f\) is
unrestricted. Then \(f\) is incident in every such placement
if and only if its component in \(K\) is \(P\) or \(D\).
\end{corollary}

\begin{proof}
If \(f\) is forced, the assumed placement is faithful for
\(K\). Unless the component is one of the two exceptions,
it has an independent drawing by
Corollary~\ref{cor:stress-minimum}. Deleting \(f\) makes
the component 2-degenerate, so the opening lemma applies.
The converse is Pappus's or Desargues's theorem.
\end{proof}

The qualification on the other pairs is important.
Kocay's theorem for \((10_3)_2\)~\cite[Theorem~1]{KocayAlmost}
uses an additional harmonic conjugacy. For example, in his
notation take \(A,B,C\) to be the coordinate points,
\(D=(1,1,1)\), \(E=(1,2,0)\), \(P=(-3,-2,1)\).
His subsequent joins and meets give
\[
 Q=(1,0,-3),\quad R=(-3,-3,1),\quad
 S=(0,2,3),\quad T=(-11,-3,1).
\]
All the other named statuses and distinctions hold, while
the line form \((-2,1,-19)\) of \(ET\) evaluates to \(-15\)
at \(P\). The harmonic hypothesis cannot be dropped.

\section{Disjoint obstructions and nonstraight lines}
\label{sec:nonstraight}

Call an induced copy of \(P^-\) or \(D^-\) a \emph{block}
in this section. Its two degree-two vertices are its
\emph{ports}, written \(x,L\). Let \(b(G)\) count these
copies by vertex set.

\begin{lemma}\label{lem:disjoint-blocks}
Distinct blocks in a subcubic graph are vertex-disjoint.
\end{lemma}

\begin{proof}
The completed graphs \(P,D\) are 3-edge-connected.
Indeed, a two-edge cut in a cubic bipartite graph has
one crossing in each orientation, so either side has \(s\)
labels of each class and one deficient label in each.
Counting point pairs on its lines gives
\(3s-2\leq\binom{s}{2}\), whence \(s\geq7\).
This is impossible on both sides at orders nine and ten.
There is no bridge. Consequently every proper nonempty cut
inside a block has size at least two, and equality separates
its ports.

Strict containment was excluded in the minimality argument
of Theorem~\ref{thm:six}. If two blocks \(S,T\) overlap
without containment, put \(I=S\cap T\). The internal cut
from \(I\) to \(T\setminus S\) has at least two edges.
These leave \(S\), so they use both available port slots of
\(S\). In particular both its ports belong to \(I\).
Interchanging the blocks gives the same conclusion for
\(T\). But the cut from \(I\) to \(S\setminus T\) now has
size two and fails to separate the ports of \(S\), a
contradiction.
\end{proof}

\begin{corollary}\label{cor:weighted-deletion}
In a connected ordinary \((n_3)\) configuration with
\(n\geq11\), the minimum number of named lines whose removal
leaves a faithfully straight-line realisable incidence
structure is \(b(G)\). For nonnegative line costs the minimum
cost is the sum, over the blocks, of the cheapest line cost
in the block. The dual assertions hold for points.
\end{corollary}

\begin{proof}
Every block must be hit. Deleting one line of each block
suffices, since taking an induced subgraph creates no new
forbidden induced pattern, and no forbidden cubic component
was present initially.
\end{proof}

In particular an induced side of a two-edge cut in a connected
ordinary cubic input is faithfully realisable precisely when
it contains no block. Such a side has no cubic component.
This gives an intrinsic recognition criterion for both sides.

\subsection{Reinserting the nonstraight lines}

A topological drawing here has the prescribed incidences
exactly, and distinct points and distinct pseudolines.
In our affine constructions the pseudolines agree with straight lines outside bounded
intervals, and every pair crosses exactly once. We count the
named pseudolines that are not straight, independently of
the number of corners in their descriptions.

\begin{theorem}\label{thm:bends}
For a connected ordinary \((n_3)\) configuration of order
\(n\geq11\), the minimum number of nonstraight lines in a
topological drawing is \(b(G)\). There is an attaining drawing
with rational marks and rational piecewise linear pseudolines.
\end{theorem}

\begin{proof}
Every block needs a nonstraight internal line by its forced
incidence, and the blocks are disjoint. When there are no
blocks use Theorem~\ref{thm:six}. Assume there is at least one.

Delete all blocks to obtain the core. The core has no cubic
component, since such a component would already be closed
in the connected input. By Theorem~\ref{thm:six} it has a
faithful rational drawing, possibly empty. Each block has
one incoming connection at its point port and one outgoing
connection at its line port. Hence the blocks form chains
\[
             Mx_1,\quad L_1x_2,\quad\ldots,\quad
             L_{k-1}x_k,\quad L_ka
\]
between core lines \(M\) and core points \(a\), or a ring
with cyclic subscripts. A ring has at least two blocks.

\smallskip
\noindent\emph{Initial placement.}
We first restore every port flag \(x_iL_i\) temporarily.
For a chain choose \(x_1\) generally on \(M\), the remaining
\(x_i\) generally in the plane, and put \(L_i=x_ix_{i+1}\),
where \(x_{k+1}=a\). For \(k=1\) this works if \(a\notin M\).
For \(k\geq2\) it works even if \(a\in M\). The first point
can avoid every other old line and all old points. The last
line varies in the pencil at \(a\). Every intervening join has
a free endpoint, and every unrequired alignment involving the
new marks is avoidable. In particular when \(k=2\) and
\(a\in M\), choose \(x_2\) off \(M\).
These choices can be made successively for chains sharing
anchors. For a ring of length at least three take a general
polygon.

Two situations require a limiting placement. For a singleton
chain with \(a\in M\) put \(x=a\) provisionally and take a
fresh general line \(L\) through \(a\). If several such chains
share an anchor, they share the entire pair \(a,M\).
Indeed two different other anchors together with the two
block connections would give degree at least four at the
shared anchor. Choose mutually distinct new lines for these
chains. For a two-block ring put \(x_1=x_2=z\) provisionally
at a fresh point and take two distinct general lines
\(L_1,L_2\) through \(z\).

Mount a full rational Pappus or Desargues drawing on each
chosen flag \(x_iL_i\). The residual projective flag
stabiliser has point orbits \(x_i\), the rest of \(L_i\),
and its complement, and the dual line orbits.
Thus a new point on \(L_i\) can avoid every old point and
every other old line. A new line through \(x_i\) can avoid
every old point away from \(x_i\) and every old line.
The remaining orbits are open. The invertible triangular
matrices in a flag-adapted basis have dense rational points,
so these finite exclusions hold simultaneously.
In particular all lines are distinct, even in the limiting
placement. The only coincident marks are the declared
clusters. Apart from the temporarily restored flags, the
only unwanted incidences are at these clusters.

Choose a rational affine chart in which every mark and every
pairwise line intersection is finite. Choose the horizontal
coordinate so that all lines are nonvertical and distinct
initial marked locations have different abscissae.
All line slopes are then distinct.

\smallskip
\noindent\emph{Separating the clusters.}
Translate each exceptional singleton block as a rigid drawing
by \(t\) times a nonzero rational vector parallel to its core
line \(M\). Use pairwise distinct velocities at the same
anchor, leaving \(a,M\) fixed. Thus \(x(t)\in M\), and all
marks in this cluster separate. Every other stationary line
through \(a\) meets \(M\) only at \(a\). Every translated line
through its own \(x(t)\) has direction different from \(M\)
and therefore misses all the other marks of this cluster.

For the two-block ring keep the first block fixed and
translate the second in a rational direction parallel to
none of the initial lines through \(z\). A line through either
translated mark misses the other one. All translated blocks
in these exceptional cases have no external flags beyond
the indicated connections.

\smallskip
\noindent\emph{Bending the port lines.}
Write each current port line as \(v=m_Lu+c_L(t)\).
Choose a fixed continuous rational piecewise linear function
\(h_L\) of \(u\), equal to one on an interval about the
initial abscissa of \(x\), and zero outside a slightly
larger interval containing no other distinct initial marked
abscissa. Replace the line by the graph
\[
                    v=m_Lu+c_L(t)+\delta_L(t)h_L(u).
\]
At an ordinary block take \(\delta_L(t)=t\). At a separated
cluster take
\[
                 \delta_L(t)=v_y(t)-m_Lu_y(t)-c_L(t),
\]
where \(y\) is the required outgoing target, either \(a\)
or the other mark of the two-block ring. The relative
displacement of \(y\) and \(x\) is not parallel to \(L\).
Thus this discrepancy is a nonzero constant times \(t\).

For sufficiently small positive \(t\) the plateau contains
the whole separated cluster. The modified line passes through
its target and misses its own \(x\). At a shared singleton
anchor it misses every other moving mark as well, since the
line of its direction through \(a\) differs from \(M\).
The other two internal marks on each \(L\) are outside the
support of the modification. At ordinary blocks the required
external contact remains outside that support. All prior
nonincidences away from the clusters persist by continuity.
This verifies every named contact and every required miss.

Let \(\eta>0\) be the least initial slope separation.
Take rational \(t>0\) small enough that
\[
          |\delta_L(t)|\,\operatorname{Lip}(h_L)<\eta/3
\]
for every modified line. The difference of the heights of
any two resulting curves is strictly monotone in \(u\),
with opposite signs at the two ends of the real axis.
Hence they cross exactly once, including when both curves
were modified at the same cluster. Exactly one line per
block has been bent.
\end{proof}

\subsection{The extremal number of nonstraight lines}

Following the topological question in~\cite[Section~2.11,
Question~1]{Grunbaum}, write \(t(n)\) for the largest minimum
number of nonstraight lines over connected ordinary
configurations of order \(n\). No order of crossings is
prescribed.

\begin{theorem}\label{thm:extremal-bends}
Every connected ordinary configuration of order \(n\geq9\)
has an exact topological realisation, and
\[
 t(n)=
 \begin{cases}
 0,&n\in\{9,11,12,13,14,15\},\\
 1,&n\in\{22,23\},\\
 \lfloor n/9\rfloor,&\text{otherwise}.
 \end{cases}
\]
\end{theorem}

\begin{proof}
All order-nine configurations have straight drawings.
At order ten only \(T\) needs attention. We record an explicit
one-line modification for this classical exception.

Name four points \(X_i\), their six joins \(J_{ij}\), a point
\(Y_{ij}\) on each join, and four lines \(L_i\) containing
the three \(Y_{ij}\) with \(j\ne i\), with unordered
subscripts. This is \(T\). Take \(X_1,X_2,X_3\) to be the
coordinate points and \(X_4=(1,1,1)\). Use
\[
 L_1=(2,2,1),\qquad L_2=(1,1,1),\qquad L_3=(2,1,1)
\]
and \(Y_{ij}=J_{ij}\cap L_i\) for \(i<j\).
The nine straight lines have exactly the required incidences.
Represent \(Y_{14},Y_{24},Y_{34}\) by
\[
 U=(-3,2,2),\qquad V=(-1,2,-1),\qquad W=(1,1,-3).
\]
For \(L_4\) projectivise the positive linear arcs
\(U,V,W,-U\) in that order. Their three defining vectors
form a basis, so the resulting curve is simple. For the lines
\(L_1,L_2,L_3\), followed by the \(J_{ij}\) in lexicographic
order, the signs on \(U,V,W\) are
\[
            0++,\quad +0-,\quad --0,\quad +--,\quad ---,
            \quad 0--,\quad --+,\quad -0+,\quad ++0 .
\]
Continuing to \(-U\) gives exactly one crossing with each
line, including crossings at marked vertices. Every other
marked point belongs to an old line already crossed at one
of \(U,V,W\), excluding extra incidences. Choose a rational
functional positive on \(U,V,W\), avoiding the marks and old
line intersections, as the affine chart functional. The
point at infinity on the last arc gives collinear straight
tails. This proves the assertion at order ten.

Now suppose \(n\geq11\), and write \(b=b(G)\).
We have \(9b\leq n\). If the remaining core has \(s\)
points and \(s\) lines, at most \(b\) line slots and \(b\)
point slots in it went to the blocks. Losing a slot on a
line costs at most two point pairs. Square-freeness gives
\[
                         3s-2b\leq\binom{s}{2}.
\]
For orders 11 through 15 a block would give \(b=1\) and
\(1\leq s\leq6\), which is impossible. At orders 22 and 23
two blocks would give \(2\leq s\leq5\), also impossible.
Theorem~\ref{thm:bends} gives all the claimed upper bounds.

For the matching examples we use the Pappus and Desargues
substitutions, cf.~\cite[Section~2.3]{Grunbaum}.
A nonempty chain of blocks can connect any free core line
slot to a free core point slot. Any cycle passing through
a block from outside uses a path of at least five internal
edges between its ports, since restoring its missing edge
creates no square. Thus such substitutions preserve
square-freeness even for incident anchors.

For \(n=16,17,22,23\) take the cyclic translates of
\(\{0,1,3\}\) on \(n-9\) points, remove one flag and
splice in a Pappus block. The six signed differences are
distinct, the cyclic table is connected and it has no bridge.

For the other \(n\geq18\), write \(n=9b+r\) with
\(0\leq r\leq8\). Use \(b\) blocks, of which \(r-s\)
are Desargues blocks and the others Pappus blocks, with
the following core sizes.
\[
\begin{array}{c|c}
\text{case}&s\\ \hline
 b=2,\ r=0,1,2&0\\
 b=2,\ r=3&1\\
 b=2,\ r=6,7,8&6\\
 b\geq3&\min(r,6)
\end{array}
\]
When \(s=0\) form a ring. For \(s=1,2,3\) take respectively
a single edge, a three-edge path and a hexagon.
For the remaining cores start from the Fano triples
\[
                   123,\ 145,\ 167,\ 246,\ 257,\ 347,\ 356
\]
and perform the indicated deletions.
\[
\begin{array}{c|c|c|c|c}
s&\text{points}&\text{lines}&\text{edges left}
 &\text{deficit per class}\\ \hline
4&1,2,4&123,145,246&9&3\\
5&1,2&123,246&12&3\\
6&1&123&16&2
\end{array}
\]
These cores are connected. At sizes \(1,2,3\) the respective
deficits per class are \(2,3,3\). In every positive-size
case the deficit is at most \(b\). Pair opposite free slots
and use a nonempty chain for each pair, distributing all
\(b\) blocks. The resulting connected ordinary configuration
has the prescribed order and at least \(b\) disjoint
obstructions. This proves the lower bounds.
\end{proof}

\section{Weak representations and ignored flags}
\label{sec:weak-drawings}

There is a further distinction between bending a line and
ignoring a flag. In this section a weak straight representation
uses distinct points and distinct straight lines and permits
additional incidences. Ignoring a specified flag removes its
requirement without imposing its absence.

\subsection{Prescribed omissions}

Let \(G\) be a connected ordinary \((n_3)\) configuration
with \(n\geq11\). For a set \(F\subseteq E(G)\) of ignored
flags put \(H=G-F\), retaining every label. Call a block
\emph{intact} if none of its internal edges belongs to \(F\).
Write \(U_F\) for the graph obtained from \(H\) by inserting
the missing port flag \(xL\) of every intact block.

\begin{theorem}\label{thm:omissions}
With this notation the following assertions hold.
\begin{enumerate}
\item \(H\) has a faithful straight realisation if and only
if \(F\) meets the internal edge set of every block of \(G\).
The minimum number of such erasures is \(b(G)\).
\item \(H\) has a weak straight representation if and only
if \(U_F\) has no four-cycle. In the affirmative case there
is a rational drawing whose incidence relation is exactly
\(U_F\).
\end{enumerate}
\end{theorem}

\begin{proof}
The blocks of \(H\) are precisely the intact blocks of \(G\).
Indeed, if a block of \(H\) had an additional internal edge
in \(G\), its endpoints would have to be the two ports,
since every other vertex already has degree three.
Restoring that edge would give a closed cubic component
\(P\) or \(D\) of \(G\), impossible by connectedness and
the order assumption. There is likewise no forbidden cubic
component in \(H\). The first assertion now follows from
Theorem~\ref{thm:six} and Lemma~\ref{lem:disjoint-blocks}.

For the second assertion, each intact block forces its
missing port flag even in a weak representation.
In the Pappus picture no point on one carrier can lie on
the other carrier, since a named cross join would then
duplicate a carrier. In the Desargues picture each triangle
is nondegenerate by distinctness of its three side lines.
The centre and the three corresponding side intersections
are distinct named points, and the corresponding joins and
sides are distinct named lines. Thus the respective
projective theorems apply with surplus incidences allowed.
Consequently every edge of \(U_F\) must hold. A square in
\(U_F\) is impossible.

Conversely, suppose \(U_F\) is square-free. If there are
no intact blocks apply Theorem~\ref{thm:six} to \(H\).
Otherwise remove the intact blocks. The remaining induced
core has no block and no cubic component, so has a faithful
rational drawing. Each intact block has at most one
incoming connection at its point port and one outgoing
connection at its line port. Thus the blocks form chains,
possibly with either or both ends free, and rings.

The only ways in which restoring the port flags can create
a square are a singleton chain between incident core anchors
and a ring of two blocks. To see this, consider an inserted
edge \(xL\) on a square. The other path between its endpoints
has length three. It cannot be internal to the block, whose
completion is square-free. Since the only available exits
are the two ports, it must use both external connections.
The middle edge is either the flag of the two core anchors
or the restored flag of a second block. In the latter case
both blocks have used their external slots on each other.
Both possibilities are excluded by hypothesis.

We may therefore use the initial straight placement in the
proof of Theorem~\ref{thm:bends}, without any coincident
marks or subsequent bending. At a free end introduce a
temporary general core anchor of the required class.
If a singleton chain has a temporary anchor, choose its
two anchors nonincident. For longer chains the interior
points are free, and for a ring of length at least three
use a general polygon. Mount the complete blocks by the
rational flag stabilisers as before, then discard the
temporary anchors. The resulting drawing has precisely the
incidences of \(U_F\).
\end{proof}

\subsection{The minimum number of weak omissions}

Let \(w(G)\) be the least number of prescribed flags that
may be ignored to obtain a weak straight representation.
For this count take the block decomposition of \(G\) before
any flags are ignored. Call a singleton chain between
incident core anchors \(a,M\) a \emph{conflict at \(aM\)}.
Group the conflicts having the same core flag.

\begin{corollary}\label{cor:weak-count}
If \(G\) is a ring of two blocks then \(w(G)=1\).
Otherwise \(w(G)\) is the number of distinct core flags
at which there is a conflict. In particular
\[
                         w(G)\leq\lfloor n/10\rfloor .
\]
An optimal set of ignored flags can be found in
deterministic linear time.
\end{corollary}

\begin{proof}
A two-block ring occupies the whole connected graph.
Restoring its port flags creates a square, and ignoring
either connector breaks it. Theorem~\ref{thm:omissions}
gives the assertion.

In all other cases consider a singleton conflict at \(aM\).
If every internal flag of the block, both its connectors
and \(aM\) are retained, the restored port flag completes
a square. At least one of those original flags must
therefore be ignored.

Two conflicts sharing a core anchor have the same pair
of anchors. Otherwise the shared label would have two
different incident core edges as well as its two block
connections, contradicting the degree bound.
Together with Lemma~\ref{lem:disjoint-blocks} this shows
that the unions of the flag sets just described are
vertex-disjoint for different groups. At least one omission
per group is necessary. Conversely ignore the central
core flag \(aM\) of each group. This removes every restored
square. No new block can arise on deleting the flags,
as proved in Theorem~\ref{thm:omissions}. Thus one omission
per group suffices.

Each group uses at least nine points of a block and one
additional core point. These sets are disjoint, giving the
bound. In the two-block ring case \(n\geq18\), so the same
bound holds. The fixed-pattern search of
Theorem~\ref{thm:six} finds all blocks in linear time.
Their external neighbours and the relevant core flags
can then be inspected in constant time per block.
\end{proof}

The distinction from exact erasure is already visible in
a ring of two blocks. Two internal erasures are necessary
for an exact drawing of the remaining relation, whereas
one ignored connector suffices when surplus incidences
are allowed.

\subsection{Sharpness and counterexamples}

\begin{proposition}\label{prop:weak-failure}
For every \(n\geq90\), the maximum of \(w(G)\) over
connected ordinary configurations of order \(n\) is
\(\lfloor n/10\rfloor\). Already at order 30 there is a
connected example requiring three omissions.

There is also a connected linear incidence structure on
20 points and 20 lines, with every point of degree three,
one line of size two, one of size four and all other lines
of size three, whose Levi graph is bridgeless and which
has no weak straight representation.
\end{proposition}

\begin{proof}
Start with a block \(P^-\) or \(D^-\), with point port
\(x\) and line port \(L\). Adjoin a point \(a\), a line
\(M\) and the three flags
\[
                         xM,\qquad aM,\qquad aL .
\]
Call the resulting piece an atom. It has respectively
ten or eleven labels of each class. Its only deficient
vertices are \(a,M\), both of degree two.

Every weak representation of the internal block forces
\(x\in L\), as in Theorem~\ref{thm:omissions}. The distinct
lines \(M,L\) would then contain the two distinct points
\(x,a\). Hence at least one prescribed flag of the atom
must be lost. The abstract atom is square-free, since the
old distance from \(x\) to \(L\) is at least five and the
new path has length three. It is bridgeless by the
3-edge-connectivity of the completed block and the addition
of a path between existing vertices.

Take \(k\geq3\) disjoint atoms and add the flags
\(a_iM_{i+1}\) cyclically. The resulting graph is connected
and cubic. A cycle using a connector must traverse all
\(k\) connectors and at least one internal edge in each
atom. Its length is therefore at least six. Each atom
forces a separate omission.

Three Pappus atoms give order 30 and require three
omissions. More generally, for \(n=10k+r\), \(k\geq9\)
and \(0\leq r\leq9\), use \(r\) Desargues atoms and
\(k-r\) Pappus atoms. This gives order \(n\) and requires
at least \(k\) omissions. Corollary~\ref{cor:weak-count}
gives equality.

For the final assertion take two Pappus atoms \(B_0,B_1\).
Add \(a_1M_0\) and \(a_0J_1\), where \(J_1\) is one of
the original Pappus carriers of the second atom.
A square meeting both atoms would require the absent
flag \(a_1J_1\). The two connectors lie on a common cycle
and neither atom has a bridge. Every point now has degree
three, \(M_1\) has size two, \(J_1\) has size four and
the other lines have size three. Either intact atom
precludes a weak straight representation.
\end{proof}

Under the distinct-label convention, the order-30 example
contradicts the assertion of~\cite[Theorem~2.6.1]{Grunbaum}
that any prescribed single flag can be left unrestricted.
It also contradicts the at-most-one formulation
of~\cite[Theorem~2.3]{DI}, even with a free choice of the
omission. The order-20 example disproves sufficiency of
the cut-edge condition in~\cite[Theorem~3.2]{DI} for the
given signature. It does not concern the separate existence
of some geometric structures with that signature.

The issue in reversing a degree deletion is that a forced
join or meet may duplicate an existing label. Extra
incidences alone can force such a duplication. These
comparisons refer to the stated modern formulations with
distinct labels. We make no claim about historical
conventions in which points or lines may be repeated.

\section{Formal verification and reproducibility}\label{sec:verification}
The formal development uses Lean 4.24.0 and pinned Mathlib. The specific compiler and library commits are, respectively,
\begin{center}
\nolinkurl{797c613eb9b6d4ec95db23e3e00af9ac6657f24b}\\
\nolinkurl{f897ebcf72cd16f89ab4577d0c826cd14afaafc7}.
\end{center}
The finite computations use explicit natural-number and integer data. The source includes soundness proofs for the relevant checkers and kernel evaluations of the concrete certificates. Programs used to discover pivots, permutations or coordinates are not assumptions in the final statements.

Several independently checked proof families contain coincident auxiliary names. Their linkage consistently renames each selected declaration cone and submits it to kernel replay. For the two nested inductive types the linker obtains canonical recursor metadata from a temporary kernel environment, checks equality of the generated and renamed recursor types, then applies the full unmodified \nolinkurl{Lean.Environment.replay} to the entire selected cone. This is implemented in \nolinkurl{KeelNested}. No theorem hypotheses, proofs or kernel checks are skipped.

\begin{sloppypar}The final file \nolinkurl{HarborResultFixed.lean} assembles the eleven terminal fields in \nolinkurl{Config.branchProofs}. The exhaustive dispatch produces \nolinkurl{Config.largeVerified};\allowbreak{} \nolinkurl{Config.exactRational},\allowbreak{} \nolinkurl{Config.originalReal} and \nolinkurl{Config.ordinaryRationalRedraw} follow by the literal reduction. The separate file \nolinkurl{ConfigurationLiteralAuditFixed.lean} imports the final result and explicitly checks the original statements rather than relying on the abbreviations: for each \(n\), each incidence relation \(E:\mathrm{Fin}(n)\times\mathrm{Fin}(n)\to\mathrm{Prop}\), the first two conclusions have hypotheses \(10<n\), \texttt{Ordinary E} and \texttt{ThreeConnected E}, and produce an affine realisation over \(\R\) and \(\Q\), respectively. The third assumes \texttt{Ordinary E} and an affine realisation over \(\R\), and concludes an affine realisation over \(\Q\). The definitions impose distinct points, distinct genuine lines and the exact incidence equivalence of Section~2.\end{sloppypar}

The five final axiom reports, and the three literal-audit reports, list only \nolinkurl{propext},\allowbreak{} \nolinkurl{Classical.choice} and \nolinkurl{Quot.sound}. The source archive includes the 1,304 selected project modules, the ordered replay plan, exact source hashes, observed compiled object hashes and available logs. The final theorem and the literal audit were also recompiled from a fresh extraction with the pinned prechecked dependency objects, yielding identical axiom logs. Earlier parts were checked using the original pinned dependencies and verified checkpoints; this is not a claim that all 1,304 project modules were freshly recompiled from the extracted archive in one additional independent run. A reader can reproduce the full source build using the supplied instructions and pinned public Lean and Mathlib revisions. The additional results in Sections~\ref{sec:recognition}--\ref{sec:weak-drawings} are written deductions using these verified theorems and additional finite exact checks. They have not themselves been formalised in Lean. The new support files include a standalone decision implementation, catalogue replay, and graph and finite crossing controls; these do not replace the general proofs.

\section{Concluding Remarks}
The forbidden-subgraph theorem covers arbitrary finite
incidence graphs of maximum degree three, including unequal class
sizes, but not arbitrary rank-three matroids. The linear-time bound
concerns recognition, not the bit size of rational coordinates.
For ordinary configurations the incomplete Pappus and Desargues
subconfigurations account exactly for faithful straight-line deletion
and nonstraight pseudolines. The weak-representation examples show why
distinctness of labels must be kept explicit in reverse constructions.

\backmattersection{Competing interests}
\nocompetinginterests
\backmattersection{Funding}
\nofunding
\backmattersection{Data and code availability}
The accompanying Lean 4 support archive preserves the original source, inventory and verification logs. The directory \nolinkurl{v2/} contains the additional exact rank, graph and topological checks, the pinned input coordinate tables, and a recognition implementation with regression tests. These scripts support the new written arguments but do not constitute a Lean verification of the extended universal theorems. The archive includes replay instructions and the unchanged prior release manifest.
\backmattersection{Use of AI tools}
The author used OpenAI's Astra 6.3 to carry out their research strategy and assist with proof development, Lean formalisation and manuscript preparation. The author takes full responsibility for the content.

\end{document}